\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multicol,graphicx}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks=true,linkcolor=linkred,citecolor=citeblue,urlcolor=urlgreen,pdfusetitle,bookmarksnumbered=true,pdflang={en}]{hyperref}

\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}%
  {1.5ex plus .3ex}{.6ex}{\normalfont\bfseries}}
\makeatother
\setlist[enumerate]{itemsep=2pt, topsep=3pt}
\setlist[itemize]{itemsep=2pt, topsep=3pt}
\allowdisplaybreaks[1]
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\cO}{\mathcal O}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{30 December 2026}
\newcommand{\reviewtitle}{\maketitle\tableofcontents}
\tikzset{mid/.style={draw,rounded corners=1pt,align=center,font=\small,inner sep=5pt},
main/.style={mid,thick,fill=black!5},ext/.style={mid,dashed,draw=citeblue},
arr/.style={-{Stealth[length=2mm]}}}
\title[CM graphs on the level-one line]{Signed graphs in every CM order and the\\ integral indices of eleven level-one classes}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\re}{\operatorname{Re}}

\begin{document}
\begin{abstract}
For the level-one family we prove nonvanishing of the normalized
signed graph at every CM order away from the two elliptic invariants.
We show that four times the descended class and every unaveraged quadratic projection are integral. We determine the descent character and a necessary condition for
a nonzero quadratic projection. A quartic example has no such
projection. We supply the two geometric inputs of the graph calculation for
CG~6 and CG~7 and determine both tame kernel orders from the
graph periods and finite upper bounds. We also give real certificates
covering all eleven level-one rows. The graph index is computed in the
torsion-free integral lattice of the quadratic field selected by the
twisted CM character. In the two large cases it is eight, or
thirty-two for the class multiplied by four. Varying the curve in the square gives a cyclic subgroup generated by half the graph of the discriminant square root. In the two large cases this subgroup has index four. We determine its change under isogeny constraints and count cyclic kernels of each multiplier. We specify separately
the comparison used to pass from this computation to a $p$-adic
endpoint and deduce an orbit formula under the same input. The real calculation uses no syntomic comparison.
\end{abstract}
\reviewtitle
\par\medskip\begingroup\small\noindent\textbf{Main results.} \hyperref[t:main14]{\ref*{t:main14}~indices}
$\cdot$ \hyperref[t:descent15]{\ref*{t:descent15}~descent}
$\cdot$ \hyperref[t:nonzero15]{\ref*{t:nonzero15}~orders}
$\cdot$ \hyperref[t:orbit15]{\ref*{t:orbit15}~orbit}
$\cdot$ \hyperref[t:allcurves16]{\ref*{t:allcurves16}~all curves}
$\cdot$ \hyperref[t:isog17]{\ref*{t:isog17}~prescribed isogenies}.\par\endgroup\medskip

\section{Which integer is to be computed?}
The same trace appears twice in the level-one problem. In the real regulator
it gives a period on a CM graph, and at a finite place it
evaluates the fourth column of a Frobenius matrix once the
comparison in Section~\ref{sec:end15} is made. For the eleven rational rows the integer
multiplying a primitive regulator is common to these two uses.
We determine it on the real side first.
The labels CG refer to Cohen and Guillera \cite{CG}. Our table uses
the order of the level-one rows in \cite{II}. Write $M=j(z)$,
$z=x_0+iY$, $Y=\sqrt d/2$, with $x_0=-1/2$ for odd $d$ and
$x_0=0$ otherwise. Here $-d$ is the order discriminant. Fix
\begin{align*}
 T&=\sqrt{1-1728/M}>0,\qquad \lambda=i\sqrt d,\qquad
 \lambda T=r\sqrt{-f},\quad r>0,\\
 F&=\Q(\sqrt{-f}),\qquad m_f=\#K_2(\cO_F).
\end{align*}
The fundamental discriminant of $F$ is $-f$. The numbers in the
table specify $r$ since $r^2=d(M-1728)/(fM)$. Write
$\chi=\chi_{-f}$ and $L=L(2,\chi)$. In $\Lambda_F=K_3(\cO_F)/
\mathrm{torsion}$ orient the generator $\xi_F$ by positive imaginary
Beilinson coordinate at the displayed embedding. The single-valued
coordinate $P$ is twice the imaginary projection, retained in
$i\mathbb R$. Let $b_{-f}$ be the rational cyclotomic class
normalized by $P(b_{-f})=2i\sqrt f L$.

\begin{introtheorem}[The eleven signed indices]\label{t:main14}
The graph of $\lambda$ applied to the normalized nodal class of
Lemma~\ref{l:nodal14} descends rationally to a class $\gamma$ in
$\Lambda_F\otimes\Q$. In each row
\[
       \gamma=c\,b_{-f}=n\,\xi_F,\qquad n=2m_fc/f.
\]
In particular $n$ is the index of $\Z\gamma$ in $\Lambda_F$.
\end{introtheorem}
The proof ends in Section~\ref{sec:real15}, with a second
derivation for the two large rows in Section~\ref{sec:tame16}.
\begin{center}
\small
\begin{tabular}{rrrrrrr}
\toprule
CG&$d$&$M$&$f$&$m_f$&$c$&$n$\\
\midrule
1&7&$-3375$&15&2&15&4\\
2&11&$-32768$&8&1&64&16\\
3&19&$-884736$&24&1&96&8\\
4&27&$-12288000$&120&6&80&8\\
5&43&$-884736000$&15&2&360&96\\
6&67&$-147197952000$&1320&52&$1320/13$&8\\
7&163&$-262537412640768000$&40020&2312&$20010/289$&8\\
8&8&8000&20&1&20&2\\
9&12&54000&15&2&45&12\\
10&16&287496&132&4&33&2\\
11&28&16581375&255&12&$85/2$&4\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Scope, sources and order of proof}
The CM entries and weights come from \cite[Sections 3--4]{II}.
Section~\ref{sec:tame16} determines both larger tame kernels
using upper bounds reconstructed in Appendix~\ref{app:orders16}.
Here we prove the integral bound and the
initial condition for the real primitive and use a common analytic
estimate on three kinds of path segment. The two large index-eight
computations do not require a proof of the higher-level Eisenstein
formula (40). The link to the other papers is the trace of a single class.
The companion article \cite{II} gives the analytic endpoint from the truncated sum.
The comparison manuscript \cite{Comparison} explains how to read
a relative coordinate from its fourth column. Here the same
class is evaluated over the complex numbers to determine the
lattice coefficient before Section~\ref{sec:end15} substitutes
it in the local formula.

For the application to finite sums we use the exact transfer of
\cite{II}. Z.-H.~Sun \cite[pp.~1--2 and formula (8.2)]{Sun}
proves six congruences at cutoff one without the earlier transfer
and crystalline comparison assumptions, and obtains the all-cutoff
versions under the prime conditions of his Section 7. We credit
his matrix method and the earlier results cited there. The target
here is the value of the limiting normalized error.
Y.-T.~Li and Z.-H.~Sun \cite{LiSun} supply further finite
evaluations and local results, including their Corollary 9.2 for
the denominator $1458$. The latter is outside the level-one table.
We claim no priority for those results.

\subsection*{Descent without a class-number restriction}
Here is a general version of the field selection in
Theorem~\ref{t:main14}. For an arbitrary finite CM value $M\ne0,1728$
choose $T^2=1-1728/M$. Take any nonzero trace-zero endomorphism
of $E_T$ with eigenvalue $\lambda$ on differentials. Thus
$\lambda^2$ is a negative integer. Write
\[
 K=\Q(M),\quad \delta=\lambda T,\quad K'=K(\delta),\quad
 H_0=K'(T,i,\sqrt3),\quad \Lambda_L=K_3(\cO_L)/\mathrm{torsion}.
\]
Use the normalized signed class $\mathcal N$ of
Lemma~\ref{l:nodal14} and write
$\beta=\pi_*\Gamma_\lambda^*\mathcal N_T$ for graph pullback
followed by trace along the elliptic curve. This lies in
$\Lambda_{H_0}\otimes\Q$. Write $r_2(L)$ for the number of pairs
of complex embeddings of a number field.

\begin{introtheorem}[The field selected by the signed graph]\label{t:descent15}
The extension $K'/K$ is quadratic. There is a unique $\beta'\in\Lambda_{K'}\otimes\Q$ restricting to
$\beta$. One has
\[
  4\beta'\in\Lambda_{K'},\qquad
  \iota\beta'=-\beta'\quad\text{for }\quad
                     \iota(\delta)=-\delta.
\]
The minus space has rational dimension
$r_2(K')-r_2(K)$. Let $H/\Q$ be any finite Galois extension
containing $H_0$, and let $\varepsilon$ be a nontrivial quadratic
character of its Galois group cutting out $F\subset H$. With
$\beta_H$ the restriction of $\beta$, set
\[
      \Gamma_F=(1-\tau)\operatorname{cor}_{H/F}(\beta_H),
                \qquad 1\ne\tau\in\Gal(F/\Q).
\]
Then $\Gamma_F\in\Lambda_F$. A necessary condition for
$\Gamma_F\ne0$ is
\[
          F=\Q(\sqrt{-f})\quad\text{and}\quad
                   \delta/\sqrt{-f}\in K
\]
for a negative fundamental discriminant $-f$.
\end{introtheorem}
Proposition~\ref{p:corrected16} gives $2\beta\in\Lambda_{H_0}$
by subtracting the two axes. Lemma~\ref{l:exponent16} bounds the
remaining denominator by the group exponent. See
Section~\ref{sec:descent15}. Example~\ref{ex:32} exhibits a
nonzero graph over a quartic field with no imaginary quadratic
subfield. It is invisible to all these quadratic projections.

\begin{introtheorem}[Nonvanishing in every order]\label{t:nonzero15}
For every finite CM invariant $M\ne 0,1728$ and every nonzero
trace-zero endomorphism as above, one has
$\beta'\ne0$ in $\Lambda_{K'}\otimes\Q$.
\end{introtheorem}
Section~\ref{sec:nonzero15} proves strict positivity at the
principal lattice by a path estimate uniform in the order.
Galois conjugacy then suffices for the other lattices.

\subsection*{An endpoint for an entire orbit}
Fix $p\ge5$ and an embedding into $\overline{\Q}_p$. Choose an
arithmetic Frobenius lift $\sigma$. For
$\alpha\in G_H=\Gal(H/\Q)$ set
$w_\alpha=1/\alpha M$, $\delta_\alpha=\alpha\delta$, and let
$e_\alpha$ be the CM weight of \cite[Section 3]{II} for
$\alpha M$. Its expression in the graph frame is given in
Section~\ref{sec:end15}. Put
\[
 g_j=\frac{(6j)!}{(3j)!(j!)^3},\qquad
 W_\alpha(n)=\sum_{j<n}(e_\alpha+j)g_jw_\alpha^j.
\]
When every $w_\alpha$ is a $p$-unit, denote by $U_\alpha$
the locally analytic interpolation of
\[
 U_\alpha(n)=
 \frac{W_\alpha(pn)-p(\sigma\delta_\alpha/\delta_\alpha)
                   \sigma(W_\alpha(n))}
      {p^3 n^3g_n(\sigma w_\alpha)^n}\quad(n\ge1).
\]
Existence is by \cite[Theorem 12.9]{II} after clearing denominators.
The sheets are $\alpha T$ and $\sigma\alpha T$. For imaginary $F$
write $\Gamma_F=C_F b_{-f}$ and $\chi_F=\chi_{-f}$.

\begin{introcorollary}[Quadratic observation of the orbit]\label{t:orbit15}
Under the comparison of the smooth pair and the oriented
cyclotomic regulator in \cite[Sections 2--5, 7, 10]{Comparison},
for each imaginary $F$ as above one has
\[
 \begin{aligned}
 -2\sum_{\alpha\in G_H}\varepsilon(\alpha)\delta_\alpha U_\alpha(0)
     &=
 C_F\sqrt{-f}\, L_p(2,\chi_F\omega_p^{-1})\,
 \frac{1-\varepsilon(\sigma|_H)p^{-2}}{1-\chi_F(p)p^{-2}},\\
 &\hspace{-14mm}2m_f C_F/f\in\Z .
 \end{aligned}
\]
Here $\omega_p$ is the Teichm\"uller character and signs of square
roots are transported from the chosen complex embedding. The
integrality assertion is independent of the syntomic comparison.
\end{introcorollary}
The proof is in Section~\ref{sec:orbit15}. The rational rows of
Corollary~\ref{c:points} require no projection in order to lie
in a quadratic field. The unaveraged sum above includes every
automorphism, even those fixing the original data.

\subsection*{The subgroup obtained by varying the curve}
For an endomorphism order of discriminant $-d$, fix
$\lambda=\sqrt{-d}$ and $\theta=(\epsilon+\lambda)/2$,
where $\epsilon=0$ for even $d$ and $1$ for odd $d$. Thus the
order is $\Z+\Z\theta$. Keep the sheet $T$ fixed.

\begin{introtheorem}[All curve traces]\label{t:allcurves16}
For $M\ne0,1728$ as in Theorem~\ref{t:descent15}, take all
smooth projective geometrically connected curves $C$ and pairs
$u,v:C\to E_T$ defined over finite extensions of $H_0$.
The classes $\pi_{C*}(u,v)^*\mathcal N_T$, where $\pi_C$ is
the structure map, descend rationally to $K'$. The subgroup
generated by their descents is
\[
      \mathcal T=\Z\cdot(\beta'/2),\qquad
      8\mathcal T\subseteq\Lambda_{K'} .
\]
In each row of Theorem~\ref{t:main14} one has
$[\Lambda_F:\mathcal T]=n/2$.
\end{introtheorem}
The proof in Section~\ref{sec:curves16} explains why $\theta$
gives half the trace of $\lambda$. Thus an index for the
specified graph and an index for all curve traces answer two
different questions.

\begin{introtheorem}[Curves with a prescribed isogeny]\label{t:isog17}
In Theorem~\ref{t:allcurves16} fix isogenies
$\phi_i:E_i\to E=E_T$ and constrain the two maps to have the
form $(\phi_1 u,\phi_2 v)$ with targets $E_1,E_2$ for $u,v$.
Write $B(a+b\theta)=b$. The resulting trace subgroup equals
\[
 d_{12}\mathcal T,\qquad d_{12}\Z=
 B\big(\phi_2\operatorname{Hom}(E_1,E_2)\widehat\phi_1\big).
\]
Here the hat denotes the dual isogeny and homomorphisms are geometric.
For $\phi_1=1$, put $H=\ker\widehat\phi_2$. Then
\[
 d_{12}=\operatorname{ord}\big([\theta|_H]\ \text{in}\
     \operatorname{Hom}(H,E)/\Z\iota_H\big)
\]
with $\iota_H$ the inclusion. In CG~6 and CG~7 the index is
$4\exp H$ whenever $\#H$ has no prime divisors other than two
and three, including $H=0$ with exponent one.
\end{introtheorem}
Section~\ref{s:isog17} proves the formula and counts all cyclic
kernels by their exact multiplier.

\section*{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node[ext,text width=50mm] (q) at (-3.35,0) {Localization \cite{Q}\\
and trace \cite{Nav,HS,Sch}};
\node[ext,text width=50mm] (k) at (3.35,0) {Lattice \cite{Burns,BG}\\
Appendix~\ref{app:orders16}};
\node[mid,text width=50mm] (n) at (-3.35,-1.55) {Signed lift\\
Lemma~\ref{l:nodal14}};
\node[mid,text width=50mm] (r) at (3.35,-1.55) {Real paths and Theorem~\ref{t:nonzero15}\\
\eqref{e:path}, Section~\ref{sec:real15}};
\node[main,text width=50mm] (d) at (-3.35,-3.1) {Descent \cite{MS}\\
Theorem~\ref{t:descent15}};
\node[main,text width=50mm] (i) at (3.35,-3.1) {Eleven indices\\
Theorem~\ref{t:main14}};
\node[ext,text width=50mm] (t) at (-3.35,-4.65) {Transfers \cite{II}\\
and Gysin \cite{DM}};
\node[mid,draw=linkred,text width=50mm] (s) at (3.35,-4.65)
{Comparison input\\
pair and symbols \cite{Comparison}};
\node[main,text width=50mm] (f) at (-3.35,-6.2)
{Rational endpoints\\Corollary~\ref{c:points}};
\node[main,text width=50mm] (o) at (3.35,-6.2)
{Quadratic observation\\Corollary~\ref{t:orbit15}};
\foreach \a/\b in {q/n,n/d,n/r,k/r,r/i,d/i,t/f,s/o,f/o}
  \draw[arr] (\a)--(\b);
\draw[arr] (s.south west)--(f.north east);
\draw[arr] (i.east)--++(.40,0)|-([yshift=-5mm]o.south)-|(f.south);
\node[main,text width=50mm] (g) at (0,-7.95)
{All curve traces\\Theorem~\ref{t:allcurves16}};
\draw[arr] (d.west)--++(-.4,0)|-(g.west);
\draw[arr] (i.east)--++(.65,0)|-(g.east);
\node[main,text width=74mm] (h) at (0,-9.5) {Prescribed isogenies\\Theorem~\ref{t:isog17} and Corollary~\ref{c:kernel17}};
\draw[arr] (g)--(h);
\end{tikzpicture}
\end{center}
Thin frames indicate intermediate arguments, thick frames the
conclusions, blue dashes prior inputs, and red the separate
comparison. The descent step uses Proposition~\ref{p:corrected16} and
Lemma~\ref{l:exponent16}. The path and the lattice bound give
the two large orders in Section~\ref{sec:tame16} using the
upper bounds from Appendix~\ref{app:orders16}. The arrow from the rational calculation to the orbit
uses its general graph calculation, not the eleven certified coefficients.
For the rational endpoints the index enters at the last substitution.
For a general orbit it is replaced by the projection of
Theorem~\ref{t:descent15}.

\section{An integral class with a prescribed differential}
Let $S=\operatorname{Spec}\Z[1/6,i,\sqrt3]$ and put
$B=\mathbb A^1_S-\{1,-1\}$. Use the smooth projective family
\[
 E_T:\ Y_1^2=X_1^3-3X_1+2T,\qquad
 \eta_T=\frac{dX_1}{2Y_1},\qquad x=\frac{1-T^2}{1728}.
\]
Write $X=E_T\times_B E_T$, $s$ for interchange of the two factors,
$n_j$ for inversion of factor $j$ and $a$ for
$(T,X_j,Y_j)\mapsto(-T,-X_j,iY_j)$ on both factors.
Then $a^2=n_1n_2$. Products of two relative one-forms are ordered
by the two factors. Thus the geometric sign $s=-1$ on the two
odd factors gives the ordinary symmetric square.

\begin{lemma}\label{l:nodal14}
There exists an integral class $y\in K_3(X)$ of signs $-1$
under $s,n_1,n_2,a$. Its Adams weight-three projection divided
by $32$, denoted $\mathcal N$, has filtered top form
\[
                      \xi=12\,d\log(1-T^2)\,\eta_T^2 .
\]
\end{lemma}
\begin{proof}
\emph{Step 1. A two-torsion obstruction on the affine model.}
We work in coherent $G$-theory on singular schemes. We use
localization, homotopy invariance and resolution as in
Quillen \cite[Section 7]{Q}, and products of exact categories
as in \cite[IV, Section 6.6 and V, Sections 3, 6]{Weibel}.
Remove both origins, allow all $T$ and eliminate $T$. The result is
\[
 W:\ uv=(X_1-X_2)(X_1^2+X_1X_2+X_2^2-3),\qquad
 u=Y_1+Y_2,\quad v=Y_1-Y_2.
\]
Write $C=L\cup D$ for the union of the line and the conic in the
right hand side. The divisor $u=0$ is $C\times\mathbb A^1_v$.
Indeed $u$ is a non-zero-divisor, as is seen by reducing the
defining equation modulo $u$ in the ambient polynomial ring.
On $u\ne0$ the coordinates $X_1,X_2$ are free over $\mathbb G_m$
with parameter $u$.

We claim that every $b\in G_2(W)$ supported over $T=\pm1$ with
$sb=ab=-b$ satisfies $2b=0$. To see this, first restrict to
$u\ne0$. In degrees $j=2,3$, the groups of this open are
\[
             K_j(S)\oplus [u]\,K_{j-1}(S).
\]
For clarity, apply localization at the origin in the affine
$u$-line. The boundary of $[u]$ is one and multiplication by
classes from $S$ splits the boundary, with the parameter first.
Evaluation at $1$ splits the constant summand. Affine homotopy
invariance gives the displayed formula. In the localization of
$W$ the boundary of the second summand is pullback from $S$ to
$G_{j-1}(C)$, identifying the group of the divisor by homotopy
invariance. This follows by flat pullback from the $u$-line,
or by the two-term resolution for multiplication by $u$ and
the product formula. The pullback to $C$ is injective. Restrict
to the smooth line away from its intersections and evaluate at
$(0,0)$. The second summand of the restriction of $b$ is thus
zero. The first is zero as well, by evaluation at $X_1=X_2=0$,
$u=2$, where $v=0$ and $T=1/2$.

It follows from exactness in these two degrees that $b$ is
represented by a class $c\in G_2(C)$, unique modulo the image of
$K_2(S)$. This identification respects $s$ and $a$. They preserve
$u=0$ and act linearly on its free coordinate $v$. In particular,
$(1+s)c$ and $(1+a)c$ are each pulled back from $S$.
We check the claim on the punctured components. The intersections
$N=\{(1,1),(-1,-1)\}$ are transverse over $S$. Restriction
\[
 G_2(C)\longrightarrow K_2(L-N)\oplus K_2(D-N)
\]
is injective. Indeed pushforward from either component of $N$
factors through a section in $L=\mathbb A^1_S$ and is zero there.
For a vector bundle from $S$ the resolution is multiplication by
the section equation between two copies of its pullback. Additivity
gives zero on all higher groups too.

On $L-N$ the action of $s$ is trivial. On $D-N$ put
$A=(X_1+X_2)/2$, $B=(X_1-X_2)/(2\sqrt3)$, so $A^2+B^2=1$.
The projective conic has coordinate $t=iB/(1+A)$, with
\[
 A=(1+t^2)/(1-t^2),\qquad B=-2it/(1-t^2).
\]
The points of $N$ are $0,\infty$ and those at infinity of the
affine conic are $1,-1$. Here $s(t)=-t$ and $a(t)=1/t$.
Localization in the affine $t$-line as above gives a unique expression
\[
 c|_{D-N}=c_0+[t]b_0+[t-1]b_1+[t+1]b_{-1},
 \qquad c_0\in K_2(S),\quad b_j\in K_1(S).
\]
Indeed the three displayed units split the boundaries independently,
and $t=2$ splits the constants. At $0$ the vanishing boundary of
$(1+s)c$ gives $2b_0=0$. At $1,-1$ that of $(1+a)c$ gives
$2b_{\pm1}=0$, and that of $(1+s)c$ gives $b_1+b_{-1}=0$.
All possible correction terms $[-1]b_j$ vanish, since
$[-1]=2[i]$ and $2b_j=0$. Substituting $-t$ therefore fixes
the displayed expression. We have proved $sc=c$ by injectivity.
Hence $sb=b$, and $sb=-b$ proves the claim.

\emph{Step 2. Lifting before the sign projections.}
On the nodal affine fibre $T=\epsilon=\pm1$ the normalization
has $h=Y_1/(X_1-\epsilon)$ and $X_1=h^2-2\epsilon$.
Set $r_\epsilon^2=3\epsilon$ and
$w_\epsilon=(h-r_\epsilon)/(h+r_\epsilon)$.
The unit $w_\epsilon$ on the smooth locus lifts uniquely to
$G_1$ of the affine nodal fibre. Its boundary upstairs is the
difference of the two sections $h=\pm r_\epsilon$. These push
forward to the same node. Moreover the pushforward of $G_1$ of
the node factors through the section $h=r_\epsilon$ in the
affine normalization, so is zero by the section argument of
Step 1. This proves existence and uniqueness by localization.
Consequently inversion negates the lift, since it inverts the unit.

Take the exterior product of this lift at $+1$ with itself and
call it $z_+$. For this product over $S$ use the exact category
of coherent sheaves flat over $S$. Every coherent sheaf on the
affine flat curve admits a finite free presentation whose kernel
is torsion-free over the Dedekind base, hence flat over it. The
resolution theorem applies and tensor product over $S$ is biexact
on these categories. Permutation of the two degree-one factors
contributes a minus sign. Thus $z_+$ is already negative under
$s,n_1,n_2$. Set $z=(1-a)z_+$ on the disjoint union of the two
special squares. Since $a^2=n_1n_2$ acts trivially there on $z_+$,
all four signs of $z$ are negative. On the generic smooth part
at $+1$ its restriction is the product of the two units, and at
$-1$ it is minus the corresponding product. Indeed $a$ takes
$h$ to $-ih$, and simultaneously inverting the two units leaves
the product unchanged.

The pushforward of $2z$ to $W$ is zero by Step 1. Localization
therefore gives a lift on the smooth affine square over $B$.
Fill in the first origin while the second is still omitted. The
pushforward from the missing divisor has a left inverse, proper
projection forgetting the first factor, since its composite with
the section is the identity. Exactness makes the boundary to
$G_2$ of the divisor zero. Fill in the second origin by the same
argument with the roles reversed. We obtain an integral
$y_0\in K_3(X)$ with affine boundary $2z$.

The sign operator $D_*=(1-a)(1-s)(1-n_1)(1-n_2)$ has image in
the four indicated signs. Indeed $s$ interchanges the two
inversions and $a^2$ is trivial after the odd projections.
Consequently $y=D_*y_0$ has affine boundary $32z$. This gives the
announced denominator before any rational weight projection.
We retain $y_0$ for a sharper statement about the traced class
in Section~\ref{sec:corrected16}.

\emph{Step 3. Recovering the form, including its constant.}
The filtered de Rham realization of an Adams weight-three class
in degree three is a logarithmic top form in characteristic zero.
This follows from the logarithmic Hodge filtration on a smooth
compactification \cite{Del}. There is no filtered term of degree
two. On the generic smooth chart at a missing fibre subtract
the signed product symbol $\{T-\epsilon,w_\epsilon,w_\epsilon'\}$
using any unit lifts, the prime indicating the other factor.
Our boundary convention takes the local parameter first.
The comparison here takes place after division by $32$.
The product of units has weight two on the residue field.
Under the rational Chern character the boundary goes from
weight three to weight two by localization and purity for a
smooth divisor. Its normal line is trivialized by $T-\epsilon$,
so no higher Todd terms intervene.
The two boundaries agree, so their difference extends over
the regular local ring by localization. It has regular filtered
form there. Multiplicativity and the first Chern character of a
unit give the ordered logarithmic differentials of the symbol.
On the normalization,
\[
 d\log w_\epsilon=\frac{2r_\epsilon\,dh}{h^2-3\epsilon}
                  =2r_\epsilon\eta_\epsilon .
\]
The signed residue on each fibre is therefore
$\epsilon(2r_\epsilon)^2=12$ in the indicated frame.

Properness and connectedness give the form
$b(T)dT\,\eta_T^2$ with $b$ rational over the coefficient field.
The finite poles are at most simple and the preceding residues
fix their polar parts. For the remaining polynomial ambiguity
set $T=t^{-6}$, $X_j=t^{-2}X'_j$, $Y_j=t^{-3}Y'_j$. The new
curve has equation $Y'^2=X'^3-3t^4X'+2$ and good reduction at
$t=0$. Relatively $\eta_T=t\eta'$. The logarithmic pole bound
in this smooth model yields $t^{-5}b(t^{-6})=O(t^{-1})$.
Every nonzero polynomial part violates this bound.
Thus $b(T)=12((T-1)^{-1}+(T+1)^{-1})$, as claimed.
\end{proof}

\section{Descent and the lattice}
\subsection{The graph and its character}
The CM data in \cite[Sections 3--4]{II} can be used without
recognition of a numerical period. In the cyclic modular equation
of degree $m_0$ the branch tangent is
$v=m_0/\alpha^2$ at the fixed point, by differentiating the
linear fractional transformation there. The exact diagonal and
tangent tests of \cite[Sections 3--4]{II} give
\[
  (\alpha-\bar\alpha)^2=m_0(v+v^{-1}-2)=-d .
\]
More explicitly the degrees, read in order, are
$2,3,5,7,11,17,41,3,7,5,11$. The respective tangent factors
in the same order are
$v^2+(d/m_0-2)v+1$. Thus, for example, the two coefficients
$33/17$ and $81/41$ give $67$ and $163$.
The only possible proper overorders here have discriminants
$-3,-4,-7$, with $j=0,1728,-3375$ respectively, different from
the corresponding nonmaximal entries. Reduction of positive
primitive forms gives one class for each $-d$ in the table.
In detail one enumerates $1\le a_0\le\sqrt{d/3}$,
$|b_0|\le a_0$, $c_0=(b_0^2+d)/(4a_0)\in\Z$, $c_0\ge a_0$,
with $\gcd(a_0,b_0,c_0)=1$ and $b_0\ge0$ at either equality.
Only $a_0=1$ survives. This justifies the chosen $z$ and the
endomorphism with differential $\lambda$.

Let $H=\Q(i,\sqrt3,T,\lambda)$. The graph
$\Gamma_\lambda:P\mapsto(P,[\lambda]P)$ is defined over $H$
since Galois acts on endomorphisms compatibly with the differential,
which is faithful in characteristic zero. Let $\pi:E_T\to\operatorname{Spec}H$
be the structure map. Set
\[
                \beta=\pi_*\Gamma_\lambda^*(\mathcal N_T).
\]
Here and below we discard torsion when computing the index. Pullback is integral in vector
bundle $K$-theory and proper pushforward is integral via the
resolution identification with coherent $G$-theory. Rational
Riemann--Roch \cite[Corollary 3.6]{Nav} shifts the weight by one
under $\pi_*$ with no further terms since the tangent bundle is
trivial. Equivalently one can use the projective pushforward on
the Chern character components. Only weight two survives on
$K_3(H)_\Q$. Hence the image of $y$ is exactly $32\beta$.
Localization gives surjectivity from $K_3(\cO_H)$ since $K_2$
of each finite residue field vanishes. It follows that
$32\beta$ is integral in the number-field lattice.

We detail why even the signs of the other embeddings are fixed.
Use the Deligne comparison in which a homotopy has differential
filtered input minus Betti input. Write $\tau_n=(-1)^n\overline{(\ )}$
on complex cochains in Betti coordinates. For a homotopy $h$
with $dh=\xi_B-b$, the real Betti cocycle $b$ with twist three
is invariant under $\tau_3$. Restrict $h-\tau_3 h$ to a fibre.
Its differential vanishes there because $\xi$ has a base factor.
It defines a relative class $\alpha$ in the symmetric square.
Indeed projecting cochains to the signs of $s,n_1,n_2$ leaves
precisely the odd-odd symmetric summand in degree two.
An exact change restricts to a boundary, a twisted real change
cancels, and the third filtered step on the surface vanishes.
Passing to the component with one base differential gives
\[
               \nabla\alpha=\xi_B+\overline{\xi_B}.
\]
This is the connecting map for the filtration by base forms,
or just differentiation of periods over locally constant cycles.
For the trace use compatibility of the Beilinson regulator with
Deligne realization \cite[Theorem 5.7]{Sch} and integration on
smooth projective fibres \cite[Theorem 4.13 and the discussion
following it]{HS}. Here the tangent bundle is trivial, so the
Todd correction is one. The graph trace divides the Betti integral by $2\pi i$,
so it intertwines $\tau_3$ and $\tau_2$. It sends $\alpha$ to
$P(\beta)$ at the embedding in question.

There is no global flat symmetric square section. Off the branch
values the map to the $j$-line is a finite covering, so projective
monodromy has finite index in the modular group. In the symmetric
square the possible sign from a twist is immaterial. Two opposite
unipotents have positive powers in this subgroup, with distinct
fixed lines and zero common fixed space. Thus the primitive is
unique on the entire base. Since $\xi$ is rational, changing
$i,\sqrt3$ in the construction leaves the primitive unchanged.
Changing $T$ to $-T$ and identifying the fibres by $a$ negates it,
as $a^*\xi=-\xi$. The identification commutes with $[\lambda]$.
Changing $\lambda$ to $-\lambda$ negates the graph trace by $n_2$.
Consequently all real regulator coordinates of $\beta$ transform
by the quadratic character of $\lambda T=r\sqrt{-f}$.

Injectivity of the Borel regulator in all embeddings now yields
\[
 \gamma=[H:F]^{-1}\operatorname{cor}_{H/F}\beta,\qquad
 \operatorname{res}_{H/F}\gamma=\beta,\qquad 2^8\gamma\in\Lambda_F .
\]
Indeed restriction of the corestriction sums the conjugates over
$F$, and $[H:F]$ divides eight. Corestriction preserves integrality
by restriction of scalars on the integer rings.

\subsection{An integral trace without the projectors}\label{sec:corrected16}
There is a useful way to read the signed part directly on an
integral lift. It works for all the CM orders in
Theorem~\ref{t:descent15}. Write $H_0$ for the coefficient field
there and let $m=\deg[\lambda]$. On $E_T\times E_T$ define the
integral map to $K_3(H_0)$ by
\[
   D_\lambda(v)=\pi_*\big(\Gamma_\lambda^*v
                   -i_1^*v-m i_2^*v\big),\qquad
   i_1(P)=(P,0),\quad i_2(P)=(0,P).
\]
Here $0$ is the origin. This subtraction takes place before dividing
by any sign-projector denominator.

\begin{proposition}\label{p:corrected16}
For any lift $y_0$ of the doubled affine boundary constructed in
Lemma~\ref{l:nodal14}, one has
\[
       D_\lambda((y_0)_T)=2\beta\quad
             \text{in }\Lambda_{H_0}\otimes\Q .
\]
In particular $2\beta\in\Lambda_{H_0}$.
\end{proposition}
\begin{proof}
First compute the functional on degree two at a complex embedding.
On the two summands of bidegrees $(2,0)$ and $(0,2)$ the graph
contributes the multipliers $1,m$, respectively. These are
cancelled exactly by the two axes. On $H^1\otimes H^1$ both axes
vanish. The remaining pairing is symmetric in the two vectors,
since the adjoint of $[\lambda]^*$ is the dual isogeny acting as
$[-\lambda]^*$. Indeed in dimension two the adjoint matrix for the
alternating form is $\tr(A)I-A$ and here $\tr(A)=0$. Thus
\[
 \langle u,[\lambda]^*v\rangle
 =-\langle [\lambda]^*u,v\rangle
 =\langle v,[\lambda]^*u\rangle .
\]
The functional consequently factors through
$P_*=(1-s)(1-n_1)(1-n_2)/8$.

On the whole family consider the weight-three class $P_*y_0^{(3)}$.
Its affine boundary has the same weight-two component as twice
that of $\mathcal N$, since the boundary of $y_0$ is $2z$ and
$P_*z=z$. The top-form computation of Lemma~\ref{l:nodal14},
including the bound at infinity, gives $2\xi$. That computation
requires only the residues and the pole bound. It does not use
an $a$-eigencondition on the lift. The corresponding single-valued
fibre class therefore differs from twice that of $\mathcal N$ by
a global flat section of the symmetric square, hence by zero.
In particular this holds at every embedding of $H_0$.

By the weight shift proved above, only weight three of the lift
can contribute to the rational target. Applying the corrected
functional on its single-valued class now gives $2P(\beta)$ in
each embedding. Injectivity of the regulator gives the identity,
and the left hand side is integral by construction.
\end{proof}

\subsection{Denominators in descent}
We record the lattice argument in a form independent of the
particular auxiliary square roots. The exponent of a finite
group is the least common multiple of its element orders.

\begin{lemma}\label{l:exponent16}
For a finite Galois extension $L/J$ of number fields with group
$G$ and exponent $e$, one has
\[
           e(\Lambda_L)^G\subseteq
                 \operatorname{res}_{L/J}\Lambda_J .
\]
\end{lemma}
\begin{proof}
Write $A_L=K_3^{\rm ind}(L)$ and $T_L=(A_L)_{\rm tors}$.
By \cite[Section 3.1]{Burns}, localization and passage to the
indecomposable group identify $\Lambda_L$ with $A_L/T_L$.
The same holds over every intermediate field. We use the two
integral results of Merkurjev and Suslin
\cite[Propositions 11.1 and 11.4]{MS}. The module $T_L$ is
$H^0(L,\Q/\Z(2))$ and $A_L^U$ is the restriction of $A_{L^U}$
for every subgroup $U\subseteq G$. In particular $T_L$ is
finite cyclic. Descent of $A_L$ by itself would not imply descent
of its quotient by torsion.

Choose $x\in(\Lambda_L)^G$ and a lift $y\in A_L$. For a prime
$\ell\mid |G|$ let $U$ be a Sylow $\ell$-subgroup. For $g\in U$
of order $m$ put $z=(g-1)y$. Then
\[
       z\in T_L,\qquad (1+g+\cdots+g^{m-1})z=0 .
\]
If the $\ell$-part of $T_L$ is nontrivial, the action on it is by
a square $a$ of an $\ell$-adic unit, obtained by lifting $g$ to
the absolute group and using the cyclotomic character. For odd
$\ell$, $a\equiv1\pmod\ell$ since the action modulo $\ell$ has
$\ell$-power order. For $\ell=2$ one has $a\equiv1\pmod8$.
The scalar $1+a+\cdots+a^{m-1}$ has valuation $v_\ell(m)$.
Indeed, factor the sum for $m=\ell^r$ as a product over
$0\le j<r$ of $1+b+\cdots+b^{\ell-1}$ with $b=a^{\ell^j}$.
For odd $\ell$ each factor is $\ell$ modulo $\ell^2$ by
expansion about one, and for $\ell=2$ it is two modulo four.
This proves that $e$ kills the $\ell$-component of $z$.

Let $d_\ell$ be the prime-to-$\ell$ part of $|T_L|$.
Then $d_\ell e y$ belongs to $A_L^U$ and descends to $L^U$.
Pass to the torsion-free quotient and take corestriction from
$L^U$ to $J$. On restriction back to $L$ the sum over cosets
gives $[G:U]d_\ell e x$, since $x$ is invariant. Also $|G|x$
descends by ordinary transfer. The integers $|G|$ and all
$[G:U]d_\ell$ together have gcd one. A B\'ezout combination
applied to $e x$ proves the assertion.
\end{proof}

\subsection{The field of the graph}\label{sec:descent15}
\begin{proof}[Proof of Theorem~\ref{t:descent15}]
All the preceding steps through the equivariance of the
primitive work for the data of the general theorem. Indeed
the model of the whole family is the same. Only the graph and
the fibre at which we evaluate have changed. The specialization
to $\alpha T$ is defined over the indicated field. The
endomorphism is defined there because its differential is fixed
by the absolute Galois group of that field, and a nonzero
endomorphism of an elliptic curve in characteristic zero has
nonzero differential. The trace-zero condition ensures that each
conjugate of $\lambda$ is either $\lambda$ or $-\lambda$.

First we show that $\delta^2$ is never a square in $K$.
By \cite[Corollary 21.2]{CM} the principal lattice gives an
embedding of $K$, including when the order is not maximal.
It has real $q$, negative for odd discriminant and positive
for even discriminant. At this embedding $\Delta$ has the sign
of $q$ by its product, and $E_4>0$ by its series on positive
$q$ and by the factorization in Section~\ref{sec:real15} on
negative $q$ with $|q|<e^{-\pi\sqrt3}$. The height inequality
is strict since $-3$ is excluded. The value $E_6$ is real and
nonzero since $M\ne1728$ and $E_4^3-E_6^2=1728\Delta$.
Thus $M$ is real and $1-1728/M=E_6^2/E_4^3>0$. At this real
place $\delta^2<0$. Hence $[K':K]=2$.

For $g\in\Gal(H/K)$ put $\psi(g)=g(\delta)/\delta$. This is a
sign since $\delta^2\in K$. At any embedding $\alpha$ the two
graphs for $\alpha g$ and $\alpha$ have the same $j$-invariant.
Changing the sheet multiplies the primitive by $-1$, and
negating the endomorphism multiplies its trace by $-1$.
These are precisely the two signs in $\psi(g)$. The Borel
regulator is injective after tensoring with $\Q$ and retaining
all embeddings, so
\[
                         g\beta_H=\psi(g)\beta_H .
\]
For the rank and injectivity statements we use
\cite[Section 2.1]{Burns}. This argument also gives independence
of the auxiliary choices in the integral lift: their primitives
have the same derivative and their difference is globally flat.

The extension $H_0/K'$ is obtained by adjoining square roots
$T,i,\sqrt3$, so it is Galois of degree dividing eight. All of
its automorphisms lift to automorphisms of $H$ fixing $K'$.
Restriction to $H$ is rationally injective, because
corestriction after restriction multiplies by the degree.
It follows that $\beta$ is fixed over $K'$. Thus
\[
       \beta'=[H_0:K']^{-1}\operatorname{cor}_{H_0/K'}\beta
\]
restricts to $\beta$ by the sum-of-conjugates formula and is
unique. By Proposition~\ref{p:corrected16} the class $2\beta$ is integral.
The Galois group has exponent dividing two, so
Lemma~\ref{l:exponent16} applied to $2\beta$ shows that
$4\beta'$ is integral. A lift of the nontrivial
involution has $\psi=-1$, proving anti-invariance. The invariant
subspace is the image of restriction from $K$ by the same
averaging argument. The Borel rank in degree three is $r_2$,
which gives the asserted dimension by subtraction. Explicitly
it is $r_2(K)+s$, where $s$ counts the real places of $K$ with
$\delta^2<0$. Indeed every complex pair splits into two pairs
and each such real place contributes one new pair. In particular
$s\ge1$ by the principal lattice.

The projection to $F$ satisfies
\[
 \operatorname{res}_{H/F}\Gamma_F=
       \sum_{\alpha\in G_H}\varepsilon(\alpha)\alpha\beta_H.
\]
In fact the terms fixing $F$ give the restricted corestriction,
and applying any lift of $\tau$ gives the other coset. Restriction and transfer preserve integral lattices by extension
and restriction of scalars, as the ring of integers upstairs is
finite locally free downstairs. Also $1+\tau$ acts as zero on
$\Lambda_F$ because it factors through $\Lambda_\Q=0$.
Consequently
\[
             \Gamma_F=\operatorname{cor}_{H/F}(2\beta_H)
                         \in\Lambda_F
\]
by Proposition~\ref{p:corrected16}, independently of the degree of $H$.

If $\varepsilon|_{\Gal(H/K)}\ne\psi$, choose $g$ where the two
signs differ. Pair the displayed sum with its reindexing
$\alpha\mapsto\alpha g$. The reindexing multiplies the sum by
$\varepsilon(g)\psi(g)=-1$, so it vanishes. Equality of the two
characters is equivalent to $\delta/\sqrt{\operatorname{disc}(F)}$
being fixed by $\Gal(H/K)$, as this square root transforms by
$\varepsilon$. The fixed field is $K$. Finally $K_3$ of a real
quadratic field has rank zero. These arguments prove all parts
of Theorem~\ref{t:descent15}.
\end{proof}

The same calculation works with any field of definition enlarged
before forming the orbit. The unaveraged projection is then
multiplied by the enlargement degree. There is a useful test when
$[K:\Q]$ is even. If a quadratic component survives then
\[
       \operatorname{N}_{K/\Q}(\delta^2)
       =(-f)^{[K:\Q]}\operatorname{N}_{K/\Q}(\delta/\sqrt{-f})^2
                     \in\Q^{\times2}.
\]
In particular a negative norm excludes every quadratic component
of an orbit of even degree. This test does not force the graph
itself to vanish, as Example~\ref{ex:32} shows.

\subsection{The precise separation bound}
For $f=1320,40020$ use Section~\ref{sec:tame16}, whose starting
point is the formula below with $m_f$ left undetermined. For the smaller entries see
\cite[pp.~24--25]{BG}. The distinction between the primitive
Bloch generator there and the graph matters. In the conventions
of \cite[Corollary 2.6 and Example 2.7]{Burns} the positive
regulator in units of $2\pi i$ is
\[
 R_F=\frac{12|\zeta_F'(-1)|}{m_f}
     =\frac{f^{3/2}L}{4\pi m_f}.
\]
For the last equality use $\zeta(-1)=-1/12$ and compare the
completed odd quadratic $L$-function at $-1$ and $2$.
The pole of $\Gamma((s+1)/2)$ has residue two there.
The single-valued coordinate is $P(\xi_F)=4\pi i R_F$.
For the real calculation we may define $b_{-f}=f\xi_F/(2m_f)$.
In the normalization of \cite[Section 7]{Comparison} the
cyclotomic sum has coordinate $2i\sqrt f L$, since
$\sum_a\chi(a)\exp(2\pi i an/f)=i\sqrt f\,\chi(n)$ and one
subtracts the conjugate dilogarithm.
Thus $P(\xi_F)=i f^{3/2}L/m_f$. Dividing the two coordinates
shows that any $C b_{-f}$ has lattice coefficient $2m_f C/f$.
Writing $\gamma=C b_{-f}$ and multiplying its coefficient by $4$ using Theorem~\ref{t:descent15}, we deduce
\begin{equation}\label{e:separation}
        \frac{8m_f}{f}\, C\in\Z .
\end{equation}
This bound permits a finite separation argument without a
numerical assumption on $K$-theory.

\begin{remark}[Quadratic components of arbitrary CM orbits]
By Theorem~\ref{t:descent15} one has $\Gamma_F\in\Lambda_F$.
The preceding coefficient formula gives
$2m_f C_F/f\in\Z$ for the unaveraged projection.
These tests exhaust the rational components
for a multiquadratic field, since the trivial component also
vanishes. For other Galois groups further components may occur.
\end{remark}

\section{The real primitive and the eleven certified intervals}\label{sec:real15}
\subsection{The integration constant}
Pass to the good model over $T=t^{-6}$ of Lemma~\ref{l:nodal14}.
Here $\eta_T=t\eta'$ and $d\log(1-T^2)$ has a simple logarithmic
pole. The right side of the equation for $\alpha$ is therefore
$O(|t|)$ in a smooth flat frame for the coefficients of
$dt,d\bar t$. Radial integration gives a limit and integration
along a circle of radius $\delta$ changes the value by
$O(\delta^2)$. The limit is consequently independent of the ray.
Lift $a$ by $t\mapsto e^{\pi i/6}t$. Its action on the central
curve in the good coordinates is
$(X',Y')\mapsto(e^{4\pi i/3}X',-Y')$. Its cube acts by inversion.
On the symmetric square the cube thus acts trivially, whereas the
limit of the primitive must be anti-invariant under $a$. The
limit is zero. In the upper half-plane this is the point
$\rho=-1/2+i\sqrt3/2$ on the selected sheet.

\subsection{Flat coordinates and trace}
Put $q=e^{2\pi i w}$, $v_w=(1,w)$, $\omega=2\pi i v_w$ and
$\nu=(0,1)$ in the ordered period basis with determinant pairing
divided by $2\pi i$. Thus $\langle\omega,\nu\rangle=1$.
Write $G=\sqrt{E_4}$, taking the positive root just above $\rho$
on its vertical line. In the centered Tate equation the coefficients
are $-E_4/48,E_6/864$. Scaling by a parameter with square $12/G$
gives $E_T$, whence
\[
 T=E_6/G^3,\qquad \eta_T^2=G\omega^2/12,\qquad
 d\log x=GT\,d\log q.
\]
The last equality follows by logarithmic differentiation of
$x=\Delta/E_4^3$. Hence the flat integrand is
\[
               \xi_B=(2\pi i)^3\,\frac{E_6(w)}{G(w)}v_w^2\,dw .
\]
All products in the symmetric square use the average of the two
orders. At $z$ the eigenspaces of $[\lambda]^*$ are spanned by
$\omega$ and $\nu+c_z\omega/2$ with $c_z=1/(2\pi Y)$.
Indeed the latter is proportional to $\overline{\omega}$.
For two vectors the trace pairs the first with the image of
the second. In the eigenbasis the two squares have zero trace
and the mixed product has trace $-\lambda$. On expanding one gets
\[
 R_\lambda(A_1\omega^2+B_1\omega\nu+C_1\nu^2)
    =-\lambda(B_1-c_z C_1).
\]
Since $v_w=\omega/(2\pi i)+(w-z)\nu$ at the endpoint in the
flat frame, substitution yields
\[
 R_\lambda(v_w^2)=\frac{i}{\pi}\big((w-x_0)^2+Y^2\big).
\]
Trace anti-commutes with ordinary conjugation in Betti coordinates
because its normalization divides by $2\pi i$. Integrating both
terms of $\nabla\alpha$ and dividing by $P(b_{-f})$ gives
\begin{equation}\label{e:path}
 C=\frac{8\pi^2}{\sqrt f L}\im
      \int_\rho^z \big((w-x_0)^2+Y^2\big)\frac{E_6(w)}{G(w)}\,dw .
\end{equation}
For odd $d$ use the vertical path. For even $d$ pass in order
through $-1/2+i$ and $i$ along straight segments. The estimates
below keep $G$ on the positive branch at the endpoint.
At that point $E_6$ is positive, for instance by the Fourier
bound $504\sum_{n\ge1}n^6 e^{-2\pi\sqrt2 n}<1$ for the even
rows. For the odd rows the first nonconstant term is positive
and dominates the tail, since
$\sum_{n\ge2}n^6/200^{n-1}<1$.
Passing through $i$ is regular in this model.

\subsection{Uniform error bounds for the ball calculation}
On the first segment put $t_0=\sqrt3/2$, $t=t_0+u^2$,
$Q=e^{-2\pi t_0}$, $x_1=Qe^{-2\pi u^2}$, so $q=-x_1$.
The real integrand to use in \eqref{e:path} is
\[
 2u\big(Y^2+(x_0+1/2)^2-t^2\big)
                E_6(-x_1)/\sqrt{E_4(-x_1)}
\]
where the argument of each series here denotes $q$.
Take radius $1/32$ about any point of the real $u$-interval.
Then $|u|<5/2$, $|x_1|\le Q e^{2\pi/1024}<1/200$.
The weight-four transformation law at the order-three fixed
point gives $E_4(-Q)=0$. Subtract that value and factor
$Q-x_1$. The resulting analytic identity is
\begin{align*}
 E_4(-x_1)/u^2&=480\pi Q V W,\\
 V&=\int_0^1e^{-2\pi u^2 v}\,dv,\\
 W&=\sum_{n\ge1}(-1)^{n+1}\sigma_3(n)
                  \sum_{j=0}^{n-1}Q^{n-1-j}x_1^j .
\end{align*}
In particular $|W-1|\le\sum_{n\ge2} n^5/200^{n-1}<1/4$.
The phase in $V$ has absolute value at most
$4\pi(5/2)/32<\pi/3$, so
$\re V\ge\frac12\int_0^1e^{-2\pi(5/2)^2 v}\,dv>1/80$.
Together with $Q>1/250$ this gives $|480\pi QVW|>1/20$.
Cancel $u$ against the chosen square root. The continued
integrand is holomorphic with modulus less than $6000$, since
$|t|<8$, $Y^2<41$ and
$|E_6|\le 1+504\sum_{n\ge1}n^6/200^n<6$.

On the remaining two segments, discs of the same radius in the
path parameter give $|q|<1/430$ and
$|E_4-1|\le240\sum_{n\ge1}n^4/430^n<3/5$.
The same bound $6000$ works for the full complex integrand
including the factor $dw$ per unit parameter. Taking an imaginary
part on the real interval is allowed after bounding the error
for the holomorphic function.

Divide each interval of length $\ell$ into $256$ equal pieces.
For half-length $h=\ell/512$ one has $a=32h<3/20$.
The Taylor tail beyond degree $23$ is bounded on each piece by
$6000a^{24}/(1-a)$ by Cauchy's estimate. The twelve-point
Gauss--Legendre rule integrates the truncated polynomial exactly.
Positivity of the weights bounds the sum of the two tail errors
on the entire interval by $2\ell\cdot6000a^{24}/(1-a)$.
At the nodes truncate the two Eisenstein series at $20$ and
enlarge each component by $10^{-34}$ since
$504\sum_{n>20}n^6/200^n<10^{-34}$. All series inequalities
above follow by geometric comparison using the first successive
ratio in the indicated tail.

The calculation in \texttt{vertical14.py} uses 170-bit ball arithmetic
for these rules. It computes the denominator as
\[
 L=f^{-2}\sum_{a=1}^{f-1}\chi(a)\zeta(2,a/f).
\]
It gives $|C-c|<10^{-11}$ in every row, with bounds
$8.79\cdot10^{-19}$ and $1.33\cdot10^{-16}$ in rows 6 and 7.
Using the orders proved independently in Section~\ref{sec:tame16} for the two
large cases, the exact fractions satisfy $8m_fc/f=4n$.
Since $8m_f\,10^{-11}/f<1$ in every row,
\eqref{e:separation} forces $C=c$.
This proves Theorem~\ref{t:main14}. In rows 6 and 7 the normalized
graphs have index eight, the classes $4\gamma$ have index
thirty-two. These indices refer to the torsion-free lattice.

\subsection{Recovering the two orders from the graphs}\label{sec:tame16}
For the two large rows we can reverse the arithmetic calculation.
The graphs give lower bounds for both orders. The support reduction and a single rule
for generating both relation matrices are given in
Appendix~\ref{app:orders16}. In particular this proof does not
require lists of Bloch elements or the primitivity of their images.

For either row write $f=4a_*$, $m=\#K_2(\cO_F)$ and let $B$ be
the upper bound in the following table. Denote its odd part by $b_*$.
\begin{center}
\begin{tabular}{rrrrrl}
\toprule
CG& $a_*$ & $B$ & $b_*$ & $32/B$ & Ramified primes used\\
\midrule
6&330&52&13&$8/13$&$3,5$\\
7&10005&2312&289&$4/289$&$3,5,23$\\
\bottomrule
\end{tabular}
\end{center}
By \eqref{e:separation} the number $J_m=8mC/f$ is an integer
before the value of $m$ is known. In the table of Theorem~\ref{t:main14}
the candidate $c$ is $4f/B$. Thus the estimate in the preceding
subsection yields
\[
 \left|J_m-\frac{32m}{B}\right|
 \le \frac{8B}{f}|C-c|<\frac1{289},
                    \qquad 1\le m\le B .
\]
The rational number $32m/B$ has reduced denominator dividing
$b_*\le289$. A nonzero difference from an integer has absolute
value at least $1/b_*$. Consequently $J_m=32m/B$ and $b_*\mid m$.
In particular $C=c$ already follows using only the upper bound.

To see the dyadic factor, use Tate's rank formula
\cite{Tate16}, in the form for arbitrary number fields recalled
in \cite[Section 3, p.~187]{Wu16}. Its two additional terms are
the number of real places and the number of dyadic places minus
one. Both vanish for these imaginary quadratic fields with $2$
ramified. Hence
\[
 \rk_2 K_2(\cO_F)=\rk_2\operatorname{Cl}(\cO_F[1/2]).
\]
The ideals above the odd primes listed in each row have principal
squares. A nonempty product becoming principal after inverting
$2$ would be principal before localization after multiplication
by the unique dyadic prime to a power $e=0,1$, since its square
is also principal. Its norm would be a squarefree integer bigger
than one and at most $30$ or $690$, respectively. But a positive
norm $x^2+a_*y^2<a_*$ with $x,y\in\Z$ is a square. This excludes
every such relation. In a finite abelian group the dimension of
the subgroup killed by two equals the two-rank by decomposition
into cyclic factors. We obtain $4\mid m$ and $8\mid m$,
respectively. Together with $b_*\mid m$ this gives $B\mid m$.
Since $m\le B$ we have proved
\[
 m=B,\qquad \gamma=8\xi_F,\qquad 4\gamma=32\xi_F .
\]

For a separate check of the required strict interval, let
$U=(Y-\sqrt3/2)^{1/2}$. In the vertical integral $I$ in
\eqref{e:path}, after the substitution in Section~\ref{sec:real15},
use $2048$ equal intervals, with half-length $h=U/4096$.
Use the ten nodes $x_j=(-9+2j)/11$, $0\le j<10$, on $[-1,1]$.
Their weights
\[
 w_j=\int_{-1}^1\prod_{k\ne j}\frac{x-x_k}{x_j-x_k}\,dx
                 \quad\text{have}\quad
 \sum |w_j|=5100643/181440 .
\]
The rule integrates degree nine exactly by interpolation.
Using radius $1/40$ inside the earlier discs gives the total error
bound
\[
  U\left(1+\frac12\sum |w_j|\right)
        \frac{6000(40h)^{10}}{1-40h}.
\]
This includes the negative weights. At the interior nodes use
$22$ terms of each series with tail at most
$504\sum_{n\ge23}n^6/200^n<10^{-38}$.
Independently estimate $L$ by summing $N$ terms of the Dirichlet
series with $1/n^2$ rounded down to multiples of $10^{-26}$.
For a multiple $N$ of $f$ and $D=\max_{k\le f}|\sum_{j\le k}\chi(j)|$,
the total error is at most $N10^{-26}+D/(N+1)^2$ by partial
summation, since a complete period sums to zero.
At $160$ bits with outward rounding the enclosures are
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
CG&$N$&$D$&$I$&$|8BC/f-32|$\\
\midrule
6&264000&22&$45.100646193356\pm7.0\cdot10^{-13}$&$<1.5\cdot10^{-8}$\\
7&480240&143&$172.8194840139\pm1.4\cdot10^{-11}$&$<3.0\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\end{center}
These bounds also suffice in the argument for $J_m$ by scaling
by $m/B$. Both rules use the same geometric trace calculation.
The exactness of the graph coefficient comes from the lattice
bound, independently of any local comparison.

\subsection{Nonvanishing in every order}\label{sec:nonzero15}
\begin{proof}[Proof of Theorem~\ref{t:nonzero15}]
Write $-d$ for the discriminant of the endomorphism order.
Its principal lattice has parameter $z=x_0+iY$ as in Section 1,
with $Y=\sqrt d/2$ and $x_0=-1/2$ or $0$ according as $d$ is
odd or even. The excluded invariants are precisely those of
discriminants $-3,-4$. First take $\lambda=i\sqrt d$ at this
lattice and the sheet continued from the path in \eqref{e:path}.
Since $\lambda=2z-2x_0$ belongs to the order, this is a graph
of the required kind. All the flat-frame calculations through
\eqref{e:path} apply before division by a quadratic period. Thus
\[
 P(\beta)=16\pi^2 i\im\int_\rho^z
         ((w-x_0)^2+Y^2)E_6(w)/G(w)\,dw .
\]
This formula is valid for any finite height on the indicated
path. The bounds below depend on lower bounds for heights,
independently of the numerical quadrature.

For $t>t_0=\sqrt3/2$ put $x_1=e^{-2\pi t}$ and
$Q=e^{-2\pi t_0}$. On the line $w=-1/2+it$, the factorization
above gives $E_4(-x_1)=240(Q-x_1)W$ with $3/4<W<5/4$.
Also
\[
 E_6(-x_1)\ge 1+504x_1
             \left(1-\sum_{n\ge2} n^6/200^{n-1}\right)
             > 1+504x_1\cdot 0.65 .
\]
Indeed the first omitted term is $64/200$ and all subsequent
ratios are at most $(3/2)^6/200$. The square root is positive.
For $d$ odd, $Y>t_0$ and the imaginary integrand on the
vertical segment is $(Y^2-t^2)E_6/G>0$ in its interior.

For $d$ even we have $Y\ge\sqrt2$. Use the three segments of
\eqref{e:path}. The following estimates use
$1/540<q_0=e^{-2\pi}<3/1600<1/530$, $Q<1/200$,
$1-t_0>0.13$ and $3.14<\pi<22/7$.
For example the exponential inequalities follow by summing
the exponential series through degree $32$, bounding the tail
from the first omitted term by the geometric ratio $6.3/34$,
and using $3.14159<\pi<3.14160$.
On the first segment, $x_1\ge q_0$, so $E_6>1.6$ and
\[
 0<E_4(-x_1)\le300 Q(2\pi)(t-t_0)<10(t-t_0).
\]
Since $Y^2+1/4-t^2\ge5/4$, the contribution is at least
$4\sqrt{1-t_0}/\sqrt{10}>0.45$.

On the middle segment $w=x+i$, $-1/2\le x\le0$, put
$R=E_6/\sqrt{E_4}$, $q=q_0 e^{2\pi i x}$. On $|q|\le1/320$
we have
\[
 |E_4-1|\le 240/(320-16)<4/5,\qquad
 |E_6|\le1+504/(320-64)<4.
\]
These follow by the first geometric ratios as before. Thus
$|R|<9$ and the chosen root is the one near $1$.
On the semicircle $|q|=q_0$ in the lower half-plane,
$\im E_6\ge0$ and $\im E_4\le0$. Indeed
$|\sin(n\theta)|\le n|\sin\theta|$ by the geometric sum,
and the ratio of the imaginary tail to the first mode for both
series is at most
\[
 \sum_{n\ge2} n^7/530^{n-1}
       \le (128/530)/(1-(3/2)^7/530)<1.
\]
At the two real endpoints use continuity. Also $\re E_6\ge E_6(i)=0$,
the equality at $i$ following from modularity.
The inverse square root of $E_4$ has nonnegative imaginary part
and positive real part, so $\im R\ge0$.
Consequently the contribution of the horizontal segment is at
least $\int_{-1/2}^0 2x\re R(x+i)\,dx$, since
$\re(w^2+Y^2)=x^2+Y^2-1>0$.

Expand $R=1-624q+\sum_{n\ge2}r_n q^n$, with real coefficients
$|r_n|\le9\cdot320^n$ by Cauchy's estimate. The integral of
$2x\cos(2\pi nx)$ over this interval is zero for even $n$
and $1/(\pi^2n^2)$ for odd $n$, by one integration by parts.
Absolute convergence permits termwise integration. The middle
segment therefore contributes at least
\[
 -\frac14-\frac{624}{530\pi^2}
        -\frac{(3/5)^3}{\pi^2(1-(3/5)^2)}>-0.41 .
\]
Here $320q_0<3/5$ and $n^2\ge9$ for the remaining odd modes.
Finally, on $w=it$, $1<t<Y$, $E_4>0$ and $E_6(it)>E_6(i)=0$
by the Fourier series. The last contribution is positive.
Together the three bounds prove strict positivity for every
principal even discriminant in question.

By the first main theorem of complex multiplication
\cite[Corollary 21.2]{CM}, the invariants of all lattices of
this order are conjugate over its imaginary quadratic field,
including for nonmaximal orders. Extend an embedding giving
the desired invariant to a normal number field containing the
graph data. Galois conjugation preserves nonzero rational
$K$-classes. The choices of sign of $T$ and $\lambda$ only
negate the class as proved in Section~\ref{sec:descent15}.
Any other nonzero trace-zero endomorphism is a rational
multiple of $\sqrt{-d}$ in the quadratic algebra. Its trace
functional on the odd-odd summand scales by the same factor,
since there is exactly one pullback on the second $H^1$.
At every embedding the regulator scales accordingly, so Borel
injectivity gives this scaling on rational classes. Descent
then gives $\beta'\ne0$. This proves Theorem~\ref{t:nonzero15}.
\end{proof}
The assertion concerns the class with all its embeddings. It
does not say that a single chosen real coordinate, a particular
quadratic projection or a $p$-adic regulator must be nonzero.

\subsection{A rank-one graph outside the quadratic case}
\begin{example}[The order of discriminant $-32$]\label{ex:32}
Take $z=2i\sqrt2$, $M=j(z)$ and $\lambda=4i\sqrt2$.
The lattice $\Z+\Z z$ has endomorphism ring $\Z[z]$ since
$z^2=-8$ and the image of $1$ must belong to the lattice.
The map to the lattice $\Z+\Z i\sqrt2$ gives a cyclic isogeny of
degree two. The target has invariant $8000$ by row 8.

For explicitness write a curve with the kernel point at $(0,0)$
as $y^2=x(x^2+ax+b)$, with $b(a^2-4b)\ne0$. The functions
$X=x+a+b/x$, $Y=y(1-b/x^2)$ satisfy
\[
 Y^2=X(X^2-2aX+a^2-4b),
\]
as $X^2-2aX+a^2-4b=(x-b/x)^2$ and $X=y^2/x^2$.
The resulting map has degree two by the quadratic equation for
$x$ and recovery of $y$ from $Y$, and the poles of $X$ give
the indicated kernel. Computing $c_4^3/\Delta$ on the two
models and putting $v=16(a^2/b-4)$ gives
\[
                 M=(v+16)^3/v,\qquad 8000=(v+256)^3/v^2.
\]
The second polynomial factors as
$(v-64)(v^2-7168v-262144)$. The root $64$ gives $M=8000$,
which is impossible because the endomorphism rings are different.
Reducing the first equation gives $M=461825v/64+262800$ and hence
\[
             M^2-52250000M+12167000000=0.
\]
The quadratic in $v$ has discriminant $5120^2\cdot2$. Its two
roots give distinct values of $M$ by the displayed polynomial,
or by substitution. Thus $K=\Q(\sqrt2)$. The polynomial in
$M$ is positive at zero and negative at $1728$, so one root is
between these values and the other exceeds $1728$. The chosen
embedding gives the larger root since $E_4(iY)>1$ and
$0<\Delta(iY)<e^{-2\pi Y}$ for $Y=2\sqrt2$.

At the two real embeddings $-32(1-1728/M)$ has opposite signs.
Hence $K'=K(\lambda T)$ is quartic of signature $(2,1)$.
The norm test annihilates every quadratic projection. Nevertheless
$\beta'$ is nonzero, and spans $\Lambda_{K'}\otimes\Q$.
Indeed nonvanishing follows from Theorem~\ref{t:nonzero15} and
the rational rank is one. As a check the script
\texttt{quartic15.py} encloses the imaginary regulator between
$2287.22$ and $2287.23$ in the principal embedding. No integral
index is claimed for this example.
\end{example}

\subsection{Which multiples arise from all curves?}\label{sec:curves16}
\begin{proof}[Proof of Theorem~\ref{t:allcurves16}]
Work first over a number field $L$ containing $H_0$ over which
the curve and maps are defined. The following argument is the
curve correspondence calculation by pullback and norm on the
Jacobian, written out to keep track of its integral multiplier.

Write $E=E_T$. If $u$ is nonconstant it is finite and separable,
and the sum of the images under $v$ in each unramified fibre is
a rational map to $E$. Indeed the sum over the geometric generic
fibre is invariant under the Galois group of the function field,
since it permutes the terms. By properness of $E$ and regularity
of the source curve $E$, the map extends at every omitted point.
Subtract its value at the origin and call the resulting map $w$.
It fixes zero and is an endomorphism. To see this at a complex
embedding, lift to the universal covering plane with value zero
at zero. The derivative is periodic, hence bounded and constant,
so the lift is linear. The endomorphism identity descends by
faithfulness of extension to $\C$. Write
$w=A+B\theta$, with $A,B\in\Z$. Take $w=0$ if $u$ is constant.

For invariant holomorphic or antiholomorphic forms $x,y$ on $E$,
at every embedding we have
\[
          \int_C u^*x\wedge v^*y=\int_E x\wedge w^*y.
\]
For constant $u$ both sides vanish. Otherwise remove the finite
branch set and its inverse image. On a simply connected disc with
inverse branches $s_j$ of $u$, the differential of the sum is
$w^*y=\sum_j (v\circ s_j)^*y$, by invariance and additivity of
the form under the group law. The change of variables on each
sheet gives the equality on the unramified open, using a partition
of unity. All original forms are smooth on the compact curves, so
the removed finite sets have measure zero. This proves the
identity on a basis of $H^1$ and hence on its tensor square.

The signed fibre regulator is supported on the symmetric part
of this tensor square. The scalar term of
$w=(A+B\epsilon/2)+(B/2)\lambda$ pairs by an alternating form,
so it vanishes on that part. The remaining term is exactly
$B/2$ times the graph functional for $\lambda$. The same integer
$B$ applies at each embedding, since conjugation transports the
algebraic endomorphism identity as well as the chosen generator
$\theta$. For the pushforward from $C$ the tangent bundle need
not be trivial. In Riemann--Roch its positive Todd terms raise
the weight, so their pushforwards have weight at least three
on $K_3(L)_\Q$, where only weight two occurs. Thus the comparison
of traces in Section 3 applies to this weight with no correction.
Borel injectivity gives
\[
      \pi_{C*}(u,v)^*\mathcal N_T
             =\frac B2\operatorname{res}_{L/K'}\beta'
                         \quad\text{in }\Lambda_L\otimes\Q.
\]
This also proves independence of the field of definition after
rational descent. Conversely $C=E$, $u=1$, $v=\theta$ gives
$B=1$. The resulting generator is nonzero by
Theorem~\ref{t:nonzero15}, and eight times it is integral by
Theorem~\ref{t:descent15}.

For $C=E$ and two endomorphisms
$u=a+b\theta$, $v=c+e\theta$ one obtains
\[
            w=v\bar u,\qquad B=ae-bc.
\]
Indeed evaluating the fibre sum at $u(P)$ and subtracting its
value at zero gives $\deg(u)v(P)$ for $u\ne0$, and
$\bar u u=\deg(u)$. Expand using
$\bar\theta=\epsilon-\theta$ and
$\theta\bar\theta\in\Z$. The formula also holds when $u=0$.
Finally for the rational rows every $n$ of Theorem~\ref{t:main14}
is even. In their order the indices of the full trace subgroup are
\[
            2,\ 8,\ 4,\ 4,\ 48,\ 4,\ 4,\ 1,\ 6,\ 1,\ 2 .
\]
In particular the full subgroup has index four in both large
rows and equals the full lattice in rows 8 and 10.
This proves Theorem~\ref{t:allcurves16}.
\end{proof}
The assertion concerns traces of this fixed signed class. Multiplying
the class or averaging the traces with rational coefficients changes
the subgroup. For nonrational invariants its rational span is a line
which need not exhaust the minus space of Theorem~\ref{t:descent15}.

\subsection{An index formula with prescribed isogenies}\label{s:isog17}
The fixed class is still on the original square. The constraint
concerns the maps used in taking its trace. This permits a question
about a family of curves to be answered on one finite torsion module.

\begin{proof}[Proof of Theorem~\ref{t:isog17}]
For a nonconstant $u:C\to E_1$ take the sum of the values of
$v:C\to E_2$ on its fibres and subtract the value at the origin.
As in the proof of Theorem~\ref{t:allcurves16} this gives a
homomorphism $w:E_1\to E_2$. Use zero for constant $u$.
The sum over a fibre of $\phi_1u$ first sums over fibres of $u$
and then over the preimages under $\phi_1$. If $\phi_1(P)=Q$,
the sum of $P+K$ over $K\in\ker\phi_1$, corrected by the sum at
zero, is $[\deg\phi_1]P=\widehat\phi_1(Q)$. The homomorphism of
the composite pair is therefore $\phi_2 w\widehat\phi_1$.
The previous trace formula gives $B(\phi_2 w\widehat\phi_1)\beta'/2$.
Conversely $C=E_1$, $u=1$, $v=w$ realizes every such $w$.
All maps are defined over some finite extension as allowed there.
Taking $w=\widehat\phi_2\theta\phi_1$ gives the nonzero coefficient
$\deg\phi_1\deg\phi_2$, so the subgroup has finite positive index
in $\mathcal T$.

Now $\phi_1=1$. An endomorphism $a+b\theta$ factors through
$\phi_2$ on the left exactly when its dual $a+b\bar\theta$
kills $H$. Indeed taking duals gives necessity. Conversely a map
killing $H$ is constant on fibres of the quotient by $H$, so
descends to $E_2$ and dualizing gives the desired factorization.
For the descent one can also take function fields: the functions
fixed by the translations by $H$ form the quotient function field
by the degree, and the resulting rational map extends on a smooth
projective curve. Since $\bar\theta=\epsilon-\theta$, existence
of the integer $a$ is exactly $b\,\theta|_H\in\Z\iota_H$.
This proves the order formula.

Write $H\simeq C_m\times C_{mn}$. Its $m$-torsion is all of
$E[m]$ by cardinality. A map $a+b\theta$ killing $E[m]$ is divisible
by $m$ in the endomorphism ring by the same quotient argument.
Thus both coefficients are multiples of $m$. Dividing by $m$
leaves exactly the condition to kill $[m]H$, cyclic of order $n$.
Consequently, writing $d(H)$ for the one-sided multiplier,
\[
                 d(H)=m\,d([m]H).
\]
For a cyclic group generated by $P$ of order $n$, choose a basis of
$E[n]$ and write $v$ for the coordinates of $P$. In these coordinates
\[
       d(H)=n/\gcd(n,\det(v,\theta v)).
\]
Indeed $v$ is primitive at every prime dividing $n$, so it extends
to a basis by the Chinese remainder theorem. The second coordinate
of $\theta v$ in that basis is the displayed determinant up to a
unit. Its additive order is the required multiplier. For $n=1$
take this multiplier to be one.

For CG~6 and CG~7 the minimal polynomials are $X^2-X+17$
and $X^2-X+41$. Neither has a root modulo two or three.
A determinant divisible by such a prime would give an eigenline
on the corresponding residual torsion. Thus the cyclic factor has
multiplier $n$ for $n$ supported on these primes, and
$d(H)=mn=\exp H$. Use Theorem~\ref{t:allcurves16} for the
initial index four. This proves Theorem~\ref{t:isog17}.
\end{proof}

\begin{corollary}[Distribution over cyclic kernels]\label{c:kernel17}
Let $P_\theta(X)=X^2-\epsilon X+\theta\bar\theta$ and
$R_k=\#\{x\bmod\ell^k:P_\theta(x)\equiv0\bmod\ell^k\}$.
Among cyclic subgroups $H$ of order $\ell^a$, $a\ge1$, the number
with $d(H)\mid\ell^{a-k}$ is
\[
       N_0=\ell^{a-1}(\ell+1),\qquad
       N_k=\ell^{a-k}R_k\quad(1\le k\le a).
\]
The exact count at $\ell^{a-k}$ is $N_k-N_{k+1}$ with
$N_{a+1}=0$. The rule includes primes dividing the conductor.
For arbitrary cyclic orders the counts multiply over prime powers.
\end{corollary}
\begin{proof}
The action of $\theta$ on $E[\ell]$ is nonscalar. Otherwise
$\theta-c$ for some integer $c$ kills $E[\ell]$ and would be
divisible by $\ell$ in $\Z+\Z\theta$, a contradiction. Thus
some vector $x$ and its image $\theta x$ are independent:
if every line were stable, applying stability to the sum of
two basis vectors would force the two eigenvalues to agree.
Lift $x$ to a primitive vector at level $\ell^a$. The two
vectors still form a basis since the determinant is a unit.
In this basis the action is the companion matrix of $P_\theta$.
By the determinant formula the required line must be stable
modulo $\ell^k$. A stable primitive line for $k>0$ has a unit
second coordinate by the second row $(1,\epsilon)$ of the matrix.
Normalize this coordinate to one. An eigenvalue $c$ forces the
vector $(c-\epsilon,1)$ and then exactly $P_\theta(c)=0$.
Each such line has $\ell^{a-k}$ lifts by lifting its first coordinate.
All lines are counted by dividing the number
$\ell^{2a}-\ell^{2a-2}$ of primitive vectors by
$\ell^a-\ell^{a-1}$. Primary decomposition gives the last assertion.
\end{proof}

For example at $\ell=5$ in CG~6 the polynomial has discriminant
$-67\equiv3\bmod5$. All six lines give index $20$. In CG~7
at $\ell=41$ the two distinct roots are zero and one. Two of the
$42$ lines give index four and the other forty give index $164$.

\section{The additional comparison needed for the endpoint}\label{sec:end15}
Here we use the comparison results of the companion articles \cite{II,Comparison}. The
following deduction is logically separate from the preceding
index calculation. In particular the geometric inputs are the
smooth-pair comparison and the oriented regulator of the
cyclotomic class, not a numerical match of valuations.

\begin{corollary}\label{c:points}
Assume the smooth-pair comparison, pullback, trace and
relative symbol conventions of \cite[Sections 2--5, 7, 10]{Comparison}.
For the weights below let $p\ge5$, $p\nmid M$, and put
\[
 g_k=\frac{(6k)!}{(3k)!(k!)^3},\qquad t_k=g_k M^{-k},\qquad
 W(n)=\sum_{0\le k<n}(A+bk)t_k .
\]
There is a restricted series $u\in\Z_p\langle X\rangle$ satisfying
\begin{align*}
 W(pn)-p\chi(p)W(n)&=p^3 n^3 t_n u(n)\qquad(n\ge1),\\
 u(0)&=-\frac{bc}{2r}L_p(2,\chi\omega_p^{-1})
      =\frac{C_3 M}{120}L_p(2,\chi\omega_p^{-1}),
\end{align*}
where $\omega_p$ is the Teichm\"uller character.
\end{corollary}
\begin{center}\small
\begin{tabular}{rrrr@{\qquad}rrrr}
\toprule
CG&$A$&$b$&$C_3$&CG&$A$&$b$&$C_3$\\
\midrule
1&8&63&20&7&13591409&545140134&$5/36992$\\
2&15&154&15&8&3&28&$-15/2$\\
3&25&342&$5/2$&9&1&11&$-5/8$\\
4&31&506&$5/12$&10&5&63&$-5/4$\\
5&263&5418&$5/64$&11&8&133&$-5/81$\\
6&10177&261702&$5/104$&&&&\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
\emph{1. Analytic endpoint.}
In each row $p\nmid f$ by the factorization of $M$. The character
$\sigma(\lambda T)/(\lambda T)$ for a lift $\sigma$ of arithmetic
Frobenius is therefore $\chi(p)$. The exact CM catalogue gives
$A/b=e$, the weight in \cite[Sections 3--4]{II}. Theorems 3.1
and 12.1 there give the first identity, using the latter at
$p\mid M-1728$. In that case $v_p(T^2)\ge1$ and $p\mid b$,
including $p=5$ when applicable. Uniqueness follows by continuity
and density, also giving descent of coefficients to $\Z_p$.
Write $F_{\rm dig},B_{\rm dig}$ for the upper blocks of the
extended digit matrix at $x=1/M$ and its conjugate. In the
ordinary $\theta=x\,d/dx$ jets at the characteristic-zero point,
\cite[Propositions 13.2--13.3]{II} give
\[
                 (A,b,0)p^{-3} B_{\rm dig}=-u(0).
\]
This sign comes from the upper endpoint of the telescoping sum.
Indeed the $j$th summand after digit division is $V(j)-V(j+1)$
with $V(j)=j^3 t_j Q(j)$ for the weighted quotient $Q$.
The initial value is zero and the final contribution is $-V(n)$.

\emph{2. The algebraic frame.}
For a flat vector written as in Section 4 take $J$ to consist
of the first row $GC_1/2$ and its next two derivatives along
$\theta=D/(GT)$, where $D=(2\pi i)^{-1}\partial_w$.
The first row pairs with $6\eta_T^2$ and the derivatives use
the dual connection, so all three are algebraic.
The functions $GC_1/2$ on flat vectors are $G$ times quadratic
polynomials in $w$, giving the level-one companion system
of \cite[Section 3]{II}. Indeed $D\omega=\nu$ and $D\nu=0$,
so flatness gives $DC_1=-B_1$, $DB_1=-2A_1$.
At the point where the vector is $\omega^2$, the first two
entries vanish and the third is $G/(GT)^2$. It follows that
\[
 J\xi=e_3\,d\log x/T^2,\qquad
 R_\lambda=2\lambda T(e,1,0)J,\qquad
 e=\frac{c_z-D\log G}{GT}.
\]
The last equality for the functional follows by substituting
$DC_1=-B_1$ into the second row. At $T=0$ use the regular jets
along $\delta=T\theta=-(1-T^2)\partial_T/2$.
Their determinant is nonzero by Kodaira--Spencer. Indeed the
only infinitesimal coordinate change between the short
Weierstrass equations preserving the origin is a scaling, and
fixing the coefficient $-3$ forces this scaling to be trivial.
The constant coefficient varies with derivative two. Thus the
first row and its first two derivatives span the symmetric
square at zero.

\emph{3. Both constants in the comparison.}
Work over an unramified field containing $i,\sqrt3$ and enlarge
its residue field as necessary. The family is smooth proper
over the affine $T$-line with $\pm1$ deleted. The integral
construction in Lemma~\ref{l:nodal14} supplies an absolute class
on this model. Its top form represents the filtered component
because the third Hodge step starts in degree three.
It restricts strictly to zero on each surface.
For a lift $T'=T^p+p\,g(T)$ write $\Phi$ for geometric Frobenius
in the frame $J$. On the regular open also deleting zero the
fourth column equation reads
\[
 \nabla_J(p^{-3}B_{\rm dig})
    =J\xi-p^{-3}F_{\rm dig}(J'\xi'),
\]
with target pullback including its differential. This follows
from the lower right entry $p^3$ in \cite[Lemma 13.1]{II}.
The dagger estimate of \cite[Theorem 14.1]{II} applies after
substitution. Explicitly $x(T')/x(T)^p$ differs from one by
a multiple of $p$ on the completed regular chart and its
valuation of difference stays above $3/4$ on a small strict
enlargement. Each reduction step costs at most a bounded
multiple of the enlargement exponent from $T'^{-2}$.
The positive linear margin in the digit degree survives.

Choose an unramified central section $P_0$ in the desired residue
disc. Take the constant
$g=(\sigma T(P_0)-T(P_0)^p)/p$, integral by the choice of the field,
so the lift goes through $P_0$ and its conjugate.
The ratio
$F_{\rm dig}\Phi^{-1}$ is a horizontal endomorphism. To apply
the extension argument of \cite[Lemma 8.1]{Comparison}, at
zero use the regular jet just described, at $\pm1$ the Tate
model after a possible unramified extension, and at infinity
the good cover of degree six from Section 2. In a smooth frame
a horizontal vector on an outer annulus is constant in a Taylor
basis and thus extends across the disc. In a logarithmic Tate
frame with nilpotent residue $N$, each Laurent mode $k\ne0$
vanishes since $k-N$ is invertible, also on endomorphisms.
Meromorphic extension on the tame cover implies meromorphic
extension downstairs by the Laurent expansion. Rigid GAGA then
gives an algebraic horizontal endomorphism. The finite-index
monodromy of Section 3 has scalar centralizer on the symmetric
square, by commutation with both opposite unipotents. There
is also no horizontal vector.

We can fix the scalar directly from the cusp, using the
criterion of \cite[Proposition 10.1]{Comparison}.
In the Tate frame near $T=1$ one has
\[
  \nabla\omega=\nu\,d\log q,\qquad \nabla\nu=0,\qquad
  \xi=(E_6/G)\omega^2\,d\log q .
\]
Indeed the series defining the frame in Section~\ref{sec:real15}
also give the Tate model on the open $p$-adic unit disc away from
zero after a finite extension of constants. The parameter
$x=\Delta/E_4^3=q+O(q^2)$ has integral inverse series, and
$1-T=864q+O(q^2)$ has unit leading coefficient for $p\ge5$.
The square root of $E_4$ with constant term one converges there,
by the integral binomial expansion, and $E_6/G$ has constant
term one. A dagger section restricted to an outer annulus gives
a Laurent expansion in this frame. In a covariant derivative
the $\omega^2$ component is an ordinary derivative, with zero
residue. Thus $\xi$ cannot be exact on the regular open.

By \cite[Proposition 3.2]{Comparison} the relative section $h$
of an absolute graph primitive solves the same equation with
geometric Frobenius. Write $F_{\rm dig}=c_*\Phi$.
Subtracting $c_*$ times the geometric equation gives
\[
  \nabla_J(p^{-3}B_{\rm dig}-c_*Jh)=(1-c_*)J\xi .
\]
Nonexactness forces $c_*=1$. The absence of horizontal vectors
then gives $p^{-3}B_{\rm dig}=Jh$. This step is independent of
the CM row. It explains why the fourth column can normalize
the homogeneous block as well as supply its endpoint.

For comparison, if one prescribes a second unramified ordinary
CM section $P_*$ in a distinct regular residue disc, interpolation
of $g$ is possible because the two arguments differ by a unit.
There the graph trace gives $R_{\lambda_*}\Phi=pR_{\sigma\lambda_*}$
since Frobenius on the top degree of the curve contributes $p$.
The same equality for $F_{\rm dig}$ follows from the CM row of
\cite[Theorem 3.1]{II}, multiplying by $2\lambda_*T(P_*)$.
This nonzero row gives the same scalar. The preceding residue
argument avoids requiring such an auxiliary section.

\emph{4. Fixing the fibre and transporting it.}
For precision about the remaining boundary, in the projected
summand the cohomology of the fibres is concentrated in degree
two. By Leray the absolute rigid group in degree two is the
space of global flat sections, hence zero. The connecting map
$\partial$ from fibre degree two to relative degree three is
injective. With relative differential $(v,w)\mapsto
(dv,v|_{P_0}-dw)$, the calculation in
\cite[proof of Proposition 10.5, Section 10.8]{Comparison} gives
\[
 (1-p^{-3}\phi_\sigma)\operatorname{sp}[(\xi,0)]
    =-\partial\big((1-p^{-3}\Phi_\sigma)u_0(P_0)\big)
    =-\partial\big([h_g|_{P_0}]\big).
\]
Here $u_0$ denotes the undivided point coordinate, $\phi_\sigma$
acts on the pair and $h_g$ is a primitive in the graph frame,
identified via the first projection. The second sign follows
by subtracting the boundary of $(h_g,0)$. This calculation
compares the absolute class with its own fibre restriction.
Adding a separate relative point class would change the result.

By injectivity the two point values agree. If zero was deleted
in the digit calculation, equality on its outer annulus gives
the central equality in regular jets. In the product of the
two open discs, transport $u_0(P_0)$ by the primitive of $\xi$
and transport its conjugate by the conjugate primitive.
Proposition 4.1 of \cite{Comparison} gives the point coordinates
$s(P),s^\sigma(Q)$ this way. The difference
$s(P)-p^{-3}\Phi(P,Q)s^\sigma(Q)$ solves the two-variable
column equation after applying $J$. In Taylor bases the
difference from the digit column is constant in both variables
and vanishes at the central pair. Setting $Q=\sigma P$ gives
\[
 p^{-3}B_{\rm dig}=J(1-p^{-3}\Phi_\sigma)u_0(P).
\]
This works at ramified points of the disc without a base lift
through them. In particular it does not require ordinarity at $P$.

\emph{5. Trace and twist.}
Apply the graph trace to the last display. We spell out why
this acts on the undivided coordinate, following the argument in
\cite{Comparison}. Work over a finite extension carrying the
point and endomorphism. The model has good reduction since $T$
is integral and $1-T^2$ is a unit. The endomorphism extends by
the N\'eron property. Pullback is functorial along this graph.
Use the projective trace of \cite[Proposition 3.7.3]{DM} on
cohomology. For degree and twist $(j,i)=(3,3)$ on the surface
and curve, and $(1,2)$ at the point, the filtered de Rham groups
in degrees $j-1,j$ vanish by dimension. The Frobenius cone
groups in those degrees vanish as well, since $1-p^{-i}\phi$ is
invertible in degrees $j-2,j-1,j$. Indeed every slope lies
between zero and the dimension by good reduction and duality.
Thus the connecting map from comparison cohomology in degree
$j-1$ is an isomorphism in each case, and its inverse reads
off $u_0$. The Gysin square commutes with the connecting maps,
the degree shift being even. This proves compatibility with
$u_0$ without choosing a trace on individual cochains.

On the curve, the origin class spans degree two, has trace one
and Frobenius multiplier $p$. The reduction of the graph
commutes with Frobenius into the conjugate graph by naturality
of relative Frobenius. Consequently
$R_\lambda(\Phi_\sigma v)=p\,\sigma(R_\lambda v)$.
The factor $p$ changes $p^{-3}$ to $p^{-2}$. Thus
\[
 -\frac{2\lambda T}{b}u(0)
     =(1-p^{-2}\sigma)u_0(\beta)
     =c\sqrt{-f}\,L_p(2,\chi\omega_p^{-1}).
\]
For the second equality use Theorem~\ref{t:main14},
the oriented relative symbols in \cite[Proposition 7.1]{Comparison}
and the cyclotomic factor of its Theorem 5.1. The character of
the Gauss sum gives precisely the Euler factor
$1-p^{-2}\chi(p)$. Cancelling $\lambda T=r\sqrt{-f}$ proves
the result. The equality $-bc/(2r)=C_3M/120$ in all rows is
checked with fractions in \texttt{vertical14.py}.
\end{proof}

\subsection{The entire orbit}\label{sec:orbit15}
\begin{proof}[Proof of Corollary~\ref{t:orbit15}]
For each $\alpha$ choose a nonzero integer $b$ making $be_\alpha$
integral at $p$. Apply \cite[Theorem 12.9]{II} with row
$(be_\alpha,b,0)$, source $w_\alpha$ and target $\sigma w_\alpha$.
Since $\sigma b=b$, dividing by $b$ gives precisely the function
in the introduction. In the branch case the sheet is part of
the input. This use of the open discs imposes no lower bound of
one on the valuation of $1-1728w_\alpha$ when positive.
For the corresponding fourth column $B^\natural_\alpha$ we have
by \cite[Proposition 13.3]{II}
\[
            (e_\alpha,1,0)p^{-3}B^\natural_\alpha=-U_\alpha(0).
\]
The algebraic frame in Step 2 gives
$R_{\alpha\lambda}=2\delta_\alpha(e_\alpha,1,0)J$.
Indeed the calculation there only uses the two eigenlines
and their eigenvalues. At any complex uniformization, in place
of the principal lattice, the second eigenline is still the
conjugate one and its eigenvalue is $-\alpha\lambda$. The
normalized row is independent of the nonzero scalar by which
the trace-zero endomorphism is multiplied.

Steps 3 and 4 above compare the full column on a product of open
discs. Their central sections are unramified even when the
evaluation points are ramified. Their proof uses no rationality
of the endpoint. Applying the trace calculation of Step 5 before
substitution of a quadratic period therefore gives
\[
 -2\delta_\alpha U_\alpha(0)
        =(1-p^{-2}\sigma)u_0(\alpha\beta_H).
\]
Multiply by $\varepsilon(\alpha)$ and add. These signs are
rational, so $\sigma$ fixes them. By the transfer identity in
Section~\ref{sec:descent15} and functoriality the sum on the
right is $(1-p^{-2}\sigma)u_0(\Gamma_F)$ in the common field.
The oriented cyclotomic calculation in
\cite[Theorem 5.1 and Proposition 7.1]{Comparison} gives
\[
       u_0(b_{-f})=\frac{\sqrt{-f}\,L_p(2,\chi_F\omega_p^{-1})}
                             {1-\chi_F(p)p^{-2}} .
\]
The $L$-value is in $\Q_p$ by interpolation. The square root
transforms by $\varepsilon(\sigma|_H)$. This proves the formula
including the numerator when $p\mid f$, in which case the Euler
factor in the denominator equals one. The integrality assertion
was proved in Section 3.
\end{proof}
At an unramified prime of $F$ the two factors cancel. At a
ramified prime one can take the mean of the formulas for two
arithmetic lifts differing by an inertia element acting
nontrivially on $F$. Such an element exists because inertia
maps onto inertia in the quadratic extension. The numerator
then averages to one, the same as the denominator. In a rational
row with $F=K'$ the projected graph is $|G_H|\gamma$ since
every conjugate already transforms by $\varepsilon$.

\subsection*{Finite checks at the exceptional denominators}
In particular the endpoint formulas under the comparison in the two larger rows are
\begin{align*}
 u_6(0)&=-\frac{766656000}{13}L_p(2,\chi_{-1320}\omega_p^{-1}),\\
 u_7(0)&=-\frac{85461397344000}{289}L_p(2,\chi_{-40020}\omega_p^{-1}).
\end{align*}
These denominators already imply lower bounds for the
valuations of the corresponding $L$-values at $13$ and $17$.
In fact the exact valuations require only one substitution into
Corollary~\ref{c:points}. More generally, if $u(0)=aL$ with
$a\ne0$, for every $h\ge1$ we have
\[
 aL\equiv u(p^h)=\frac{W(p^{h+1})-p\chi(p)W(p^h)}
                         {p^{3+3h} t_{p^h}}\pmod{p^h}.
\]
Indeed $u(X)-u(0)\in X\Z_p\langle X\rangle$. Thus
$v_p(L)\ge-v_p(a)$, with equality if the first such quotient
is a unit. In the two cases $t_p\equiv120/M\pmod p$ by
$(1+X)^p\equiv 1+X^p$ applied to the three factors
$\binom{6p}{3p}\binom{3p}{p}\binom{2p}p$.
For $h=1$ define $D=(W(p^2)-p\chi(p)W(p))/p^6$.
The two sums reduced modulo $p^7$ and the three residues
modulo $p$ are
\[
\begin{array}{r|r|rr|rrr}
p&\chi(p)&W(p)&W(p^2)&D&t_p&u(0)\\\hline
13&-1&53922687&27853228&8&11&9\\
17&1&311342199&79102479&5&15&6
\end{array}
\]
For direct reproduction start at $S_0=0$ and iterate
$S_{k+1}=S_k+(A+bk)\binom{6k}{3k}\binom{3k}k\binom{2k}k M^{-k}$
modulo $p^7$ using integer binomials. Since the two numerators
of the displayed coefficients are units, the valuations are
exactly one and two, respectively. This argument uses no
independent computation of a $p$-adic $L$-value.

The script \texttt{endpoint14.py} checks the primes where the
denominators are nonunits and also the common branch prime $7$.
It uses the moment calculation in \texttt{limit\_values.py}
and finite differences of the actual
sums. For the latter take $N=6p$. For each nonnegative integer $k$,
$\Delta^N X^k(0)=N!\,S(k,N)$, using the forward difference
and Stirling numbers. Since $u$ is restricted and
$v_p(N!)\ge6$, this yields
\[
 u(0)\equiv\sum_{j=1}^{N}(-1)^{j-1}\binom Nj
 \frac{W(pj)-p\chi(p)W(j)}{p^3j^3t_j}\pmod{p^6}.
\]
The following residues include the extra $e$ digits of the
$L$-value lost on multiplying by the coefficient.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
CG&$p$&$e$&$L_p\bmod p^{6+e}$&$u(0)\bmod p^6$\\
\midrule
6&13&1&10615124&1054075\\
7&17&2&2512324107&7208040\\
6&7&0&16796&85422\\
7&7&0&54756&94410\\
\bottomrule
\end{tabular}
\end{center}
The first two $L$-values have exact valuations one and two.
These checks test cancellation and sign at selected primes.
The deduction at all admissible primes uses the comparison above.

\subsection*{A second calculation at every branch}
For the right side we use the convention $B_1=-1/2$ and the
interpolation defining the Kubota--Leopoldt function. For
$p\nmid f$ and quadratic character $\chi$ of conductor $f$,
\[
 L_p(2,\chi\omega_p^{-1})=
 \frac1{pf}\sum_{\substack{1\le a<pf\\p\nmid a}}\chi(a)
 \sum_{k\ge0} B_k(-pf)^k a^{-1-k}.
\]
Indeed take $D=(p-1)p^j-1$. At $1-D$ the interpolation character
is $\chi\omega_p^{-1-D}=\chi$. Its value is
$-(1-\chi(p)p^{D-1})B_{D,\chi}/D$. In the Bernoulli polynomial
sum of modulus $pf$ the factor in parentheses arises by
deleting the multiples of $p$ from the full distribution sum.
Expand $(pf)^{D-1}B_D(a/(pf))$ as
$\sum_k\binom Dk B_k(pf)^{k-1}a^{D-k}$.
As $j$ tends to infinity, $-1/D$ tends to one,
$\binom Dk$ to $(-1)^k$, and $a^D$ to $a^{-1}$ on units.
The bound $v_p(B_k)\ge-1$ by von Staudt--Clausen gives a
uniform lower bound $k-2$ on the valuation of each term, proving
the passage to the limit. For $h$ digits truncate at $k=h+1$,
compute the numerator modulo $p^{h+1}$, then divide by $p$ and
the unit $f$. The implementation uses $h\le8$, checks the modulus
against $2^{61}$, and uses double-width integer products.

For the left side strip the powers of $p$ at each step of
\[
 t_j/t_{j-1}=\frac{24(6j-5)(6j-1)(2j-1)}{M j^3}.
\]
For $j\le N$ Legendre's formula gives
$v_p(g_j)\le3\lfloor\log_p(6N)\rfloor$, since at each level the
floor of a sum minus the sum of the four floors is at most
three. Thus $6+3+3\lfloor\log_p N\rfloor+
3\lfloor\log_p(6N)\rfloor$ digits suffice before the divisions
in the finite differences. They are checked individually.

The table \texttt{endpoint15.csv} records all
$122$ successful comparisons, covering each admissible prime
through $43$ in each row and all $21$ pairs with $p\mid M-1728$,
$p\ge5$. These are finite tests of the identity.
\section*{Limitations and open problems}
The trace uses geometric maps and the signed integral lattice
specified above. A restriction to maps over a prescribed number
field imposes an extra descent condition. The index for that
smaller collection need not follow from the geometric computation.
\section*{Code and reproducibility}
\noindent The shared software and data deposit has reserved DOI
\href{https://doi.org/10.5281/zenodo.25796106}{\texttt{10.5281/zenodo.25796106}}.
The directory \texttt{CG/} contains the programs for this article.
Its \texttt{README.md} lists the inputs, dependencies and commands.
The root manifest records the SHA-256 digest of each file.

The support searches, signed matrices and interval rules
can be reconstructed from Appendix~\ref{app:orders16} and
Section~\ref{sec:real15}. The script \texttt{signed.py}
builds both matrices directly from their bounds.
The two full signed relation indices in
Section~\ref{sec:full16} were recomputed with integer pivots
and row Hermite reduction. The two real evaluations used
python-flint 0.9.0. The independent rules use different nodes,
series truncations and evaluations of $L$. They share the
normalization in \eqref{e:path}. The finite endpoint checks
use the formulae above and do not prove a regulator comparison.

\section*{Provenance statement}
ChatGPT and Codex assisted with derivations, drafting, arithmetic
verification and proof review. The regulator conventions, integral
descent and support computations merit independent verification.

\appendix
\section{Reconstructing the two arithmetic upper bounds}\label{app:orders16}
We give the finite searches explicitly because the numerical
upper bound is crucial to the separation in
Section~\ref{sec:tame16}. In the last step we use a single rule
for the signed relations in both fields. This avoids supplying
separate lists of row indices for large minors.
Throughout the appendix $S$ denotes a set of places.

\subsection{Support for discriminant $-1320$}\label{sec:tame7}
Here $\omega=\sqrt{-330}$, $\mathcal O_F=\Z[\omega]$ and $N(a+b\omega)=a^2+330b^2$.
Write $U_S$ for the units outside a finite set $S$ of finite
places and $K^S$ for the subgroup of $K_2(F)$ generated by their
symbols. We use additive notation for symbols. By localization
and the symbol presentation of $K_2(F)$ the kernel in question
is the intersection of the kernels of the tame symbols.
By Browkin's bound in \cite[Theorem~2.1, Durham version]{BG},
it is contained in $K^S$ for $S$ consisting of the places of norm at
most $225000$, since
$64\cdot1320^{5/3}/\pi^{10/3}<225000$.

\smallskip\noindent
\emph{Small representatives.}
The reduced primitive forms of discriminant $-1320$ are
$[a,0,330/a]$ for $a=1,2,3,5,6,10,11,15$. To enumerate them
take $1\le a\le\lfloor\sqrt{440}\rfloor$, even $|b|\le a$,
and retain integral $c=(b^2+1320)/(4a)\ge a$ with
$\gcd(a,b,c)=1$, using $b\ge0$ on either boundary.
The ramified ideals over $2,3,5,11$ have principal squares and
product $(\omega)$. There are no other relations among these classes.
A principal subproduct would have a generator of squarefree
norm dividing $330$, hence of norm $1$ or $330$ by the norm form.
Thus the class group is $(\Z/2)^3$ and each class has an integral
representative on these primes of norm at most $15$.

\smallskip\noindent
\emph{Eliminating the large places.}
Order places by norm, breaking ties arbitrarily. Let $v$ have
norm $q>169$ and $S$ consist of its predecessors. Take a generator
$\pi_v$ of $v$ times a ramified ideal of norm at most $15$.
The quotient $K^{S\cup\{v\}}/K^S$ is generated by the image of
\[
 \alpha(u)=\{u,\pi_v\},\qquad u\in U_S,
\]
since $\{\pi_v,\pi_v\}=\{-1,\pi_v\}$. The tame symbol of
$\alpha(u)$ is $\bar u$. We show it detects this whole quotient.
A generating set $W$ of $U_S$ consists of $-1,2,3,5,11,\omega$
and the analogous $\pi_w$ for nonramified $w\in S$. Indeed
one removes the nonramified valuations first and then uses the
relations just proved. Hence $|w|\le\sqrt{15q}$ for $w\in W$.

For integral $S$-units $x,y$ with the same nonzero residue, call
the comparison successful if $x=y$ or all prime divisors of the
ideal $(x-y)/v$ have norm less than $q$. In the latter case
$1-x/y$ is $\pi_v$ times an $S$-unit, so the Steinberg relation
gives $\alpha(x)=\alpha(y)$. The strict inequality $|x-y|<q$
suffices. Fractions are compared by cross multiplication.

Choose one $S$-unit $C_r$ for each $r\in k(v)^\times$, with
$C_1=1$. Check
\[
 \alpha(w)=\alpha(C_{\bar w}),\qquad
 \alpha(g C_r)=\alpha(C_{\bar g r})
\]
for $w\in W$, all $r$ and multipliers $g$ generating the residue
group. The second identity, also read backwards, expresses
$\alpha(C_r)$ as the value on any word in the multipliers
representing $r$. The first identity now shows that every unit
of residue one maps to zero. This proves injectivity and permits
removal of $v$. All comparisons use strict norm bounds on the
extra factors, so conjugation deals with the second split place
even when the two places are consecutive.

Here are the two checks for the first field. At a split place
with $q>16900$, try positive integers $g\ge2$ with
$676(g+1)^2<q$. They suffice if for every prime $\ell\mid q-1$
some $g^{(q-1)/\ell}\ne1$ in $k(v)$. To choose $C_r=x/y$ use
the lattice $x\equiv r y\bmod v$ in $\mathcal O_F^2$ of
covolume $330q$. The product of complex discs of radii $\sqrt q$
and $26$ has volume $676\pi^2q>16\cdot330q$. Minkowski gives
a nonzero pair in the open product. Both entries are nonzero and
have norm less than $q$. Now
\[
 |wy-x|<(26\sqrt{15}+1)\sqrt q<q,\qquad
 |gxy'-x'y|<26(g+1)\sqrt q<q .
\]
The pair $(1,1)$ is allowed for residue one.

Otherwise enumerate integral representatives by increasing norm
$n\le23000000$ with $100n<49q^2$ and prime support of norms
less than $q$. For a rational prime dividing $n$ the relevant
norm is its square at an inert prime and the prime itself
otherwise. Take the first representative in each nonzero class.
The first check follows from $|C_r|<0.7q$ and
$\sqrt{15q}<0.3q$. Try multipliers among these representatives
of norm at most $4096$. If $M_0=\max_r N(C_r)$ and
$100M_0 N(g)<9q^2$, the triangle inequality gives the second
check. Otherwise compare $gC_r$ with $C_{\bar g r}$ directly
by factoring $N(gC_r-C_{\bar g r})/q$. A comparison can also
pass via a representative already compared with either $C_r$
or $C_{\bar g r}$, by additivity of $\alpha$. Join $r$ and
$\bar g r$ for each accepted multiplier. Connectedness certifies
generation. For inert primes encode $a+b\omega$ by its two
coordinates modulo the underlying prime. The loop over rational
primes gives $10099$ tests up to conjugation, $8612$ by discs,
$1487$ by enumeration and zero failures. This leaves precisely
the $36$ places of norm at most $169$.

\subsection{Support for discriminant $-40020$}\label{sec:tame8}
Use $U_S,K^S,\alpha$ and the comparison criterion of
Section~\ref{sec:tame7}. Here $\omega=\sqrt{-10005}$, $\mathcal O_F=\Z[\omega]$ and $N(a+b\omega)=a^2+10005b^2$. Let $S_0$ be the $39$ places of
norm at most $169$. The reduced primitive forms have
\[
  1\le a\le115,\quad |b|\le a,\quad
  c=(b^2+40020)/(4a)\in\Z,\quad a\le c,
\]
with $b\ge0$ if $a=|b|$ or $a=c$. Enumeration gives $64$ forms
and $\max a=107$. Thus the places of $S_0$ generate the class
group. By the exact sequence for principal divisors, the
valuation image $\Lambda$ of $U_{S_0}$ in $\Z^{39}$ has index $64$.
Take the integral elements of norm at most $18300$ supported there
with $b>0$ or with $b=0,a>0$. There are $165$, and their valuation
matrix has row Hermite index $64$ by integral row reduction.
Together with $-1$ they consequently generate $U_{S_0}$.

By Browkin's bound \cite[Theorem~2.1]{BG} the initial norm cutoff
$66000000$ suffices. Indeed $64^3\cdot40020^5<
66000000^3(314159/100000)^{10}$ and $\pi>3.14159$.
For each split place beyond $S_0$ choose a generator of that place
times an integral ideal of norm at most $107$ in its inverse
class. For an inert place take the rational prime. There are no
further ramified places. At a step of norm $q>169$ these choices
at preceding places, added to the initial generators, give
a generating set $W$ by removing valuations in descending order.
In particular $|w|\le\sqrt{107q}$ for $w\in W$, since the first
possible new norm is at least $173$.

As before, choose representatives $C_r$ of the nonzero residues,
$C_1=1$. Check $\alpha(w)=\alpha(C_{\bar w})$ for $w\in W$
and $\alpha(gC_r)=\alpha(C_{\bar g r})$ for every $r$ and for
elements $g$ whose residues generate. For each prime $\ell\mid q-1$
it suffices to find one successful multiplier $g$ with
$\bar g^{(q-1)/\ell}\ne1$, since their orders then have least
common multiple $q-1$. In a split pair we insist that the extra
factors after division by the chosen place have norms strictly
less than $q$. In particular a nonzero rational cross difference
divisible by $q$ alone would not certify this comparison, as it
also contains the conjugate place.

\smallskip\noindent\emph{Two choices of radii at split places.}
Suppose $q>2250000$ is split. For a nonzero residue $r$ the
lattice $x\equiv ry$ in $\mathcal O_F^2$ has covolume $10005q$.
For each real $h\ge1$ with $65536h<q$, choose a representative
$C_r(h)=x/y$ with
\[
                 |x|<\sqrt{q/h},\qquad |y|<128\sqrt h .
\]
Indeed the product of the disc areas is $128^2\pi^2q>16\cdot
10005q$, so Minkowski gives a nonzero pair. Both entries have
norm less than $q$, hence neither can vanish. Use $C_r=C_r(1)$
and take $1$ for the unit residue. For $w\in W$ the comparison
with $C_{\bar w}$ has absolute cross difference bounded by
$(128\sqrt{107}+1)\sqrt q<q$. To multiply by an integer $g\ge2$
with $65536g<q$, first replace $C_r$ by $C_r(g)$. Then compare
$g C_r(g)$ with $C_{\bar g r}$. The respective bounds are
\[
 128\sqrt q(\sqrt g+1/\sqrt g)\le256\sqrt{qg}<q,
 \qquad 256\sqrt{qg}<q .
\]
This adjustment changes the required bound from quadratic to
linear in $g$. Also $g<\sqrt q$ in our finite range.
The sieve visits each rational prime in
the range with $(-10005/q)=1$, factors $q-1$ by trial division,
and verifies the power test above under this strict bound.

\smallskip\noindent\emph{Integral lifts for the remaining split places.}
Write $\omega\mapsto t$ in the residue field. In the interval
$50000<q\le2250000$ first find the least $G\ge2$ for which the
integers $2,\ldots,G$ pass the collective power test. Check
$G^2<q$ and put $R=\lfloor(q-1)/(G+1)\rfloor$. Integral lifts
of absolute value at most $R$ suffice, since
\[
          (G+1)R<q,\qquad 2R^2+214q<q^2 .
\]
The second inequality implies $R+\sqrt{107q}<q$. The first
allows multiplication by every $g$ in the chosen interval.

Here is the precise sufficient sieve for this interval.
Use bins $L<q\le2L$, starting at $L=50000$ and doubling, with
the last bin truncated. Let $J$ be the first multiple of $64$
above $110\sqrt L$. For each $0\le b\le J/100$, $|a|\le J$,
strip from $a^2+10005b^2>0$ the powers of primes at most $2000$
whose prime ideal norms are below $L$. Accept if the remaining
integer is below $L$. This certifies support since any unstripped
inert factor occurs to even exponent. Store the accepted $a$ as
bits at positions $J+a$. For fixed $q,b$ restrict to
$a^2+10005b^2\le R^2$ and mark positions $a\pm bt\bmod q$.
Coverage means every nonzero position has been marked. Use
$C_1=1$. All primes left by this sufficient sieve are treated
individually, together with the range $169<q\le50000$.

For the individual check up to $50000$ choose a supported
integral lift in order of increasing norm up to $12000000$, or
try $a+b\omega$ with $|b|\le20$ and centered $a\equiv r-bt$.
Put $M_0=\max_r N(C_r)$. If $2M_0+214q<q^2$, the check on $W$
is automatic. Otherwise use the generating set described above,
taking a generator of smallest norm $kq'$ with $k\le107$ for each
previous split place of norm $q'$, including the possible earlier
conjugate. The opposite orientation follows by conjugation.
Try supported integers $2\le g\le100$, accepting a multiplier
immediately if $(g+1)^2 M_0<q^2$. For each remaining comparison
$x,y$ require equality or test $N(x-y)/q$ by factoring, rejecting
any extra factor of prime ideal norm at least $q$. One may also
use a supported intermediate lift from the pool or a centered
one with $|b|\le40$ by testing both links. Before multiplication
one may replace $C_r$ by a directly linked lift from the pool.
These changes preserve $\alpha$ by the Steinberg relation.

For efficiency the $194$ uncovered middle primes use a separate
version of the same individual test. Reduce
the lattice with basis $(q,0),(-t,1)$ using the scalar product
$a c+10005 b e$ on coordinate pairs. Swap vectors by increasing
length, then subtract the nearest multiple of the shorter vector
from the longer until the absolute inner product is at most half
the shorter squared length. Change sign to give determinant $q$,
writing the resulting basis as $u,v$. Starting at $(r,0)$ subtract
the nearest integer multiple of $v$ given by its second basis
coordinate, then the nearest projection onto $u$. Try translates
by $\pm k$ times $u$ and then $v$, with $1\le k\le80$, to obtain support. The verifier checks
the residue and support of every lift. It uses the same bound
$2M_0+214q<q^2$, tests the prime multipliers up to $G$ (the rest
are products), and, where necessary, uses direct links through
lattice translates as above. For a link into the target allow
$\pm k$ times either vector, $1\le k\le20$. For replacement of
the source before multiplying allow $1\le k\le50$. Only divisions by primes at most
$5000$ are needed to accept a support test here. A remaining
norm at least $q$ never certifies success.

\smallskip\noindent\emph{Inert places.}
We give a uniform criterion for any imaginary quadratic integer
lattice of covolume $A_0$. Let $p$ be inert, $q=p^2$, and
assume the generators to compare satisfy $|w|\le Bp$. Suppose
\[
      \pi c^2>4A_0,\qquad
      \max\{c^2,B\}+\tfrac12c\sqrt p<p.
\]
For each line $L\subset\mathbb F_{p^2}$ over $\mathbb F_p$ its
inverse image has covolume $pA_0$. Minkowski applied to a disc
of radius $c\sqrt p$ gives a nonzero lift $x_L$ of absolute
value at most $c\sqrt p<p$. Its residue is nonzero, since every
nonzero element of $p\cO_F$ has absolute value at least $p$.
Choose $x_{\mathbb F_p}=1$. Represent $r\ne0$ by $C_r=d x_L$
with $d$ a centered integer modulo $p$. Both factors are
supported below $q$ since each has norm less than $q$.

For centered scalars $d,e$ and their centered product $f$ we
have $|de-f|\le p^2/4+p/2<p^2$. For lines $L,H$ take the
centered scalar $t$ with $x_Lx_H\equiv t x_{LH}\bmod p$.
Then
\[
 |x_Lx_H-tx_{LH}|\le(c^2+c\sqrt p/2)p<p^2,\qquad
 |w-C_{\bar w}|\le(B+c\sqrt p/2)p<p^2.
\]
Each nonzero difference is divisible by $p$ and after division
has norm less than $q$, hence is supported below $q$.
The equal-residue comparison therefore applies first to
scalars, then to line lifts. For $r=d\bar x_L$, $s=e\bar x_H$
replace $x_Lx_H$ by $t x_{LH}$ and center the integer
product $d\cdot e\cdot t$ by two scalar comparisons. This gives
the comparison of $C_rC_s$ with $C_{rs}$. The last inequality
compares every generator with its representative.

Here $A_0=\sqrt{10005}$ and $B=\sqrt{107}$. Taking $c^2=128$
works for every $p\ge211$, since $128+\sqrt{32p}<p$ there.
For reporting the finite counts below we keep the overlapping
range up to $256$.

For $13<p\le256$ lift nonzero residues by centering both
coordinates. If necessary add $\pm ip$ to the real coordinate,
$1\le i\le80$, until the norm is supported at earlier places.
For $p\ge70$ the lifts in this calculation satisfy
$|C_r|<(p-11)p$, giving the comparison with $W$ by the triangle
inequality. For smaller $p$ check $W$ directly, with $C_{-1}=-1$.
Compare equal residues $x,y$ by testing support of $N((x-y)/p)$.
If necessary compare both with an intermediate supported lift
$y+p(a+b\omega)$ with $b=0$, $|a|<\min(100,p)$, or
$1\le|b|\le9$, $|a|\le6$. Use the collective power test with
supported $g=a+b\omega$, $0\le a\le35$, $0\le b\le3$, and
successful comparisons of $gC_r$ with $C_{\bar g r}$ for every
$r$. At $19$ also allow replacing $C_r$ before multiplication by
a directly linked supported lift differing by $p(a+b\omega)$,
$|a|\le50$, $|b|\le8$.

In summary the finite passes, counting a split pair once, are
\[
\begin{array}{l|r|r}
\text{method}&\text{accepted}&\text{largest }q\text{ allowed}\\\hline
\text{individual, small split}&2568&50000\\
\text{integral coverage}&79909&2250000\\
\text{individual, middle split}&194&2250000\\
\text{two discs, split}&1864961&66000000\\
\text{individual, inert}&18&256^2
\end{array}
\]
It follows by descending induction that the entire tame kernel
lies in $K^{S_0}$. The uniform line argument covers the other $474$ inert places through the cutoff.

\subsection{One signed relation calculation for both fields}\label{sec:full16}
In either field put $a_*=330,10005$, respectively, $\omega^2=-a_*$
and $S_0=\{v:Nv\le169\}$. Put $s=|S_0|$ and
$B_0=\prod_{v\in S_0}(Nv-1)$. We describe the entire finite matrix
by integer bounds. The calculation uses all the triples below, with
no selection of minors. For a bound $R$ set
\[
 \mathcal U_R=\{a+b\omega\in U_{S_0}\cap\cO_F:
           \ 0<a^2+a_*b^2\le R,\quad b>0\ \text{or}\ (b=0,\ a>0)\}.
\]
A positive norm is supported exactly when each rational prime
dividing it is at most $169$ and each inert divisor is at most
$13$. List the places in increasing rational prime order, with
the two roots of $-a_*$ modulo a split prime in increasing order
in $[0,p-1]$. Let $V$ be the matrix of valuation rows $v(x)$ for
$x\in\mathcal U_R$. Compute a ramified valuation by the exponent
in the norm and an inert valuation by half that exponent. In
the split case first remove the maximal common power $p^h$
from $a,b$. Add $h$ to each valuation. If any further norm
exponent remains, assign it to the unique root at which the
remaining linear expression vanishes modulo $p$.

Use the first $s$ rows $H$ of the row Hermite form of $V$, with
positive diagonal and reduced entries above the diagonal.
The computed values of $|\det H|$ in the table equal the order
of the class group, which is generated by $S_0$ in each case.
Indeed the exact sequence of fractional ideals maps
$\Z^{S_0}$ onto the class group with kernel the valuations
of $U_{S_0}$. Thus $H$ gives the entire valuation lattice.
Each row has exactly two preimages differing by sign because
$\cO_F^\times=\{\pm1\}$. Choose the preimage whose reduction
at $\omega=t\bmod l$ is a nonzero square, with $(l,t)$ from
the table. The tests $l\equiv3\bmod4$, $l>169$ and
$t^2\equiv-a_*\bmod l$ ensure uniqueness. Thus the coordinates
of $x$ in the basis starting with $-1$ are
\[
   \left(\frac{1-\left(\frac{a+bt}{l}\right)}2,\ v(x)H^{-1}\right)
                   \in(\Z/2)\times\Z^s .
\]

Take formal symbols in order $\{-1,-1\}$, $\{-1,u_i\}$,
$\{u_i,u_j\}$ for $i<j$, where $u_i$ are the chosen lifts.
There are $n=1+s+\binom{s}{2}$ columns. Start the relation
matrix $A$ with twice each of the first $s+1$ coordinate rows.
For $x=a+b\omega$, $y=c+e\omega$ in $\mathcal U_R$ impose
\[
 (a,b)<_{\rm lex}(c,e),\quad \gcd(a,b,c,e)=1,\qquad
                         x+y\in\mathcal U_R.
\]
Subtract the coordinates of $x+y$ from those of $x$ and $y$,
obtaining $(\varepsilon,h)$ and $(\eta,k)$, respectively.
Append the row
\[
 \big(\varepsilon\eta,\ (\varepsilon k_i+\eta h_i+h_i k_i)_i,
                          \ (h_i k_j-h_j k_i)_{i<j}\big)
\]
with the first $s+1$ entries reduced to $0,1$. It represents
$\{x/(x+y),y/(x+y)\}=0$ since $\{u_i,u_i\}=\{-1,u_i\}$.
Remove zero rows and duplicates up to overall sign, choosing
the first nonzero entry positive. No relation of $K^{S_0}$
is assumed to be generated by these rows. We need only that
$\Z^n/\operatorname{row}(A)$ surjects onto $K^{S_0}$.

\begin{center}\small
\begin{tabular}{rrrrrrrrr}
\toprule
$a_*$&$R$&$(l,t)$&$s$&$|\mathcal U_R|$&$|\det H|$&Triples&
 $\operatorname{size}(A)$&$[\Z^n:\operatorname{row}(A)]/B_0$\\
\midrule
330&12000&$(191,25)$&36&339&8&7576&$6490\times667$&52\\
10005&120000&$(179,52)$&39&523&64&14356&$13871\times781$&2312\\
\bottomrule
\end{tabular}
\end{center}
For the last column, eliminate unit pivots by integral row
operations. At a pivot $a_{ij}=\pm1$ subtract
$a_{kj}a_{ij}$ times row $i$ from each other row $k$, then delete
row $i$ and column $j$. This preserves the lattice index since
the eliminated relation solves for the generator integrally.
Choose a sparsest column admitting a unit pivot and a sparsest
eligible row in it. Stop at $105$ columns or when no unit pivot
remains. Take row Hermite form and multiply the nonzero diagonal
entries. Different choices in a tie leave this index unchanged.
In one run the remaining widths were $105$ and $131$.
As additional checks the two indices before division are
\begin{align*}
 &49013589127942349863804165840396985140926036358201344\cdot10^{13},\\
 &149321394985223724214788493103170626140816907807227904\cdot10^{14}.
\end{align*}

We also specify the residual-image check, since an upper bound
for the presentation alone cannot be divided by $B_0$ without it.
For each
$v$ with $q=Nv>2$, choose any generator of $k(v)^\times$ by finite
enumeration. For an element of valuation $h$ let $z$ be the
exponent of its leading unit in this generator, computed by
listing the $q-1\le168$ powers. Use uniformizer $p$ at an
unramified place and $\omega$ at an odd ramified place. At a
split place evaluate the root modulo $p^{h+1}$ on integral inputs.
For a symbol with data $(h,z),(k,t')$ the exponent of the tame
symbol is
\[
                 zk-t'h+hk(q-1)/2\pmod{q-1}.
\]
One can take every pair from $\{-1\}\cup\mathcal U_R$, or use a
basis of the same group by bilinearity. Stack these exponent rows
over all places with the rows of $\operatorname{diag}(q-1)_v$.
The row Hermite form has nonzero part the identity of sizes $35$
and $38$, respectively. The two calculations give surjectivity
onto a product of order $B_0$. The kernel on $K^{S_0}$ equals
$K_2(\cO_F)$ by localization and the support reduction. Consequently
the two group orders divide $52$ and $2312$, respectively. This
finishes the arithmetic input to Section~\ref{sec:tame16}.

\end{document}